\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Choosing labels for a future fit},
pdfauthor={Kunal Tyagi},pdfsubject={The cost of choosing all inputs before seeing the first response}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\op}{\mathrm{op}}

\newcommand{\kl}{\mathrm{KL}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\T}{\mathsf T}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\ee}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\NA}{N_{\rm fixed}}
\newcommand{\AD}{N_{\rm adapt}}
\newcommand{\Va}{\operatorname{Var}}
\newcommand{\TV}{\operatorname{TV}}
\begin{document}\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Choosing labels for a future fit\par}
\vspace{.44em}
{\large The cost of choosing all inputs before seeing the first response\par}
\vspace{.55em}
Kunal Tyagi \quad {\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par\smallskip
{\small 1 January 2027}
\end{center}

\begin{abstract}
A statistician knows the entire input law and the second moments of a linear regression. At any input in the support, the statistician can request a fresh independent label. The goal is to measure what fraction of optimal population loss will remain on a new batch after least-squares refitting on that batch. Under any fixed residual moment of order greater than two, we determine the minimax cost when all input choices must be made together. For adaptive choices we give upper and lower bounds differing only by a square root of a logarithm on one term. Under a fourth-moment bound, when the smaller of dimension and batch size is of order $\ee^{-2}$, adaptation reduces the cost of accuracy $\ee$ from order $\ee^{-3}$ to order $\ee^{-2}$. Two rounds suffice there. We use conditional sampling based on an estimated change in the quantity of interest, a separate design for heavy responses, and an exact realization of the Walsh Forrelation statistic inside a random least-squares fit. The label bounds can be implemented with a polynomial unlabeled pool when the population predictor and residual scale are supplied.
\end{abstract}

\section{What does the first set of labels reveal?}

Suppose an analyst has enough information to solve a population regression exactly. The analyst wants to know how much a new fit will reduce the training loss on the examples used to construct it. The answer need not follow from the population regression. Even with an unrestricted choice of inputs, the number of labels needed to estimate that answer can depend on whether an initial set of responses is available when making the remaining choices.

For a concrete example, suppose the fourth moment of the population residual, divided by the square of its second moment, is at most two. Take input dimension and batch size both equal to $\lceil\ee^{-2}\rceil$. If every input must be chosen in advance, the optimal number of labels is of order $\ee^{-3}$. This lower bound allows repeated inputs, correlated choices and random designs. If one follow-up batch is allowed, the optimal cost drops to order $\ee^{-2}$. In the hard example, one half of the input space identifies a direction. A response in that direction on the other half has unusually large variance. Averaging over all possible directions in advance is expensive.

The hard example is a regression on two orthonormal bases. The expected projection implements the bilinear form $f^\T Wg/m$ exactly as its cross term, where $W$ is the normalized Walsh matrix and $f,g$ are conditional mean tables. This embeds the Forrelation statistic in ordinary least squares. The dense pairing and a hidden high-variance direction in the same design give different constraints on a list fixed before any labels arrive.

The drop in training loss $1-R_k$ is one component of optimism. On a fresh test row the population risk of a fitted coefficient $\widehat\beta$ exceeds the optimum by $\E[(\widehat\beta-\beta_*)^\T\Sigma(\widehat\beta-\beta_*)]$, where $\Sigma=\E XX^\T$. This follows from the normal equations. Divide by $L$ and add $1-R_k$ to obtain the normalized expected test--training gap. That additional term can be large on unstable regressions~\cite{cost}.

The companion manuscript~\cite{labels} determines how many ordinary observations suffice and solves the chosen-input problem in dimension one. Here we address higher dimensions and distinguish two versions of the chosen-input experiment. The main model discloses the design law. Section~\ref{s:pool} instead gives a sufficient unlabeled budget with an unknown marginal and one paid label per pool row.

\section{Experiment and rates}\label{s:rates}

Let $(X,Y)$ have a finite law on $\R^d\times\R$, $d\ge1$. Define
\[
 \beta_*\in\arg\min_\beta\E(Y-X^\T\beta)^2,\qquad
 L=\E(Y-X^\T\beta_*)^2>0,\qquad e=(Y-X^\T\beta_*)/\sqrt L.
\]
Use the minimum-norm optimizer. Fix $q>2$ and assume $\E|e|^q\le2$. The statistician is given $k\ge2$, the input marginal $p_x=\Pp(X=x)$ on its positive-probability support, $\E XY$ and $\E Y^2$. These determine $\beta_*$ and $L$. The target is
\[
 R_k=\frac1L\E\min_\beta\frac1k\sum_{i=1}^k(Y_i-X_i^\T\beta)^2,
\]
where the batch in this expectation consists of $k$ independent draws from the joint law. The same row may occur more than once.

One query specifies an input $x$ and receives a response from the conditional law of $Y$ given $X=x$, independent of all past observations conditional on the chosen input. All procedures may randomize. In the fixed experiment they specify the entire list before receiving any labels. In the adaptive experiment they may use all previous answers. Write $\NA$ and $\AD$ for the least worst-case label caps achieving absolute error at most $\ee$ with probability at least $2/3$ on every admissible law. One round means all choices within the round precede all its answers.

\begin{theorem}[Chosen-label complexity]\label{th:main}
Put
\[
 h=\min(d,k),\qquad \tau=\frac{q}{q-2},\qquad
 \lambda=\frac{q}{2(q-1)}=\frac{\tau}{1+\tau},\qquad
 D=\frac hk\ee^{-\tau}.
\]
Uniformly for $0<\ee\le\ee_0(q)$, the fixed cost satisfies
\begin{equation}\label{e:fixed}
 \NA\asymp_q
 D+\min\{h^{2/q}\ee^{-2},\ee^{-2\tau}\}
  +\min\{h/\ee,\sqrt h\,\ee^{-\max(1,\tau/2)}\}.
\end{equation}
For the adaptive cost define
\[
 F=D+\ee^{-2}+\min\{\ee^{-\tau},(h/\ee)^\lambda\}.
\]
Then
\begin{equation}\label{e:adapt}
 F+\frac{\sqrt h}{\ee\sqrt{\log(2+\ee\sqrt h)}}\ \lesssim_q\ 
 \AD\ \lesssim_q\ F+\frac{\sqrt h}{\ee}.
\end{equation}
The adaptive upper bound uses at most three rounds. Two suffice for $q\ge4$ and also for $h\ge\ee^{-\tau}$. The lower bounds hold with $\|X\|\le1$, $|Y|\le1$, $\beta_*=0$ and both full marginals disclosed.
\end{theorem}

When $q\ge4$, $F\asymp_q\ee^{-2}$. For $q=3$ the additional adaptive term is $\min\{\ee^{-3},(h/\ee)^{3/4}\}$. For example, if $h\asymp\ee^{-2}$ and $k\ge\ee^{-4}$, then $\NA\asymp\ee^{-10/3}$ and $\AD\asymp\ee^{-9/4}$. Both follow without resolving the logarithm. At fixed small accuracy and growing $h$, the adaptive bounds still differ by a factor of order at most $\sqrt{\log h}$. We do not claim a complete adaptive characterization.

\begin{corollary}[Sign responses after normalization]\label{co:sign}
For $e\in\{-1,1\}$, or for the fourth-moment class with $\E[e^2\mid X]\le2$ everywhere,
\[
 \NA\asymp\ee^{-2}+\sqrt h/\ee,\qquad
 \ee^{-2}+\frac{\sqrt h}{\ee\sqrt{\log(2+\ee\sqrt h)}}\lesssim\AD\lesssim\NA .
\]
\end{corollary}

\subsection{Where adaptive choices save a power}\label{s:power}

Place $h\asymp\ee^{-x}$ and $k\asymp\ee^{-y}$ with fixed $0\le x\le y$. By a power we mean the limit of the logarithm of the budget divided by $\log(1/\ee)$. For these scalings the remaining logarithmic factor has power zero. Put $d_0=\tau+x-y$. The powers of $\NA$ and $\AD$ are respectively $\max(d_0,f)$ and $\max(d_0,g)$, where
\begin{align*}
 f&=\max\big\{\min(2+2x/q,2\tau),\,
             \min(1+x,x/2+\max(1,\tau/2))\big\},\\
 g&=\max\{2,1+x/2,\min(\tau,\lambda(1+x))\}.
\end{align*}
Thus the difference is positive precisely when $f>g$ and $d_0<f$. Figure~\ref{fig:powers} sets $d_0\le0$ to isolate the two competing powers. At smaller $k$ the common diagonal can reduce the advantage.

\begin{corollary}[Largest polynomial saving]\label{co:power}
Over fixed polynomial scalings the largest power of $\NA/\AD$ is
\[
 \begin{cases}
 4/q,&q\ge4,\ \text{attained at }x=2,\\
 \tau-1,&2<q<4,\ \text{attained at }x=2\tau .
 \end{cases}
\]
One may take $y=x+\tau$. This does not determine an exact supremum of the ratio over unbounded dimensions at a fixed accuracy.
\end{corollary}
\begin{proof}
It suffices to maximize $f-g$ since the common term cannot increase the difference. For $\tau\le2$, $f$ follows $2+2x/q$, $2\tau$ and $1+x/2$ with switches at $2\tau$ and $4\tau-2$, while $g$ switches from $2$ to $1+x/2$ at $2$. The largest difference occurs at $2$, and $f>g$ exactly on $0<x<4\tau-2$. When $\tau>2$, the three branches of $f$ become $2+2x/q$, $2\tau$ and $(x+\tau)/2$, with switches at $2\tau,3\tau$. The adaptive branches $2,\lambda(1+x),\tau,1+x/2$ switch at $1+2/\tau,\tau,2\tau-2$. These formulas follow by comparing adjacent affine terms. The two possible peaks of $f-g$ are at $1+2/\tau$ and $2\tau$, giving $(1-1/\tau)(1+2/\tau)$ and $\tau-1$. The latter is larger. Beyond $3\tau$ the difference is $\tau/2-1>0$. In this case $f>g$ at every $x>0$.
\end{proof}

\smallhead{Constants and confidence.}
The powers hold for fixed $q$. For example, Cauchy--Schwarz in \eqref{e:bands} costs a factor $(1-2^{-(q-2)})^{-1/2}$ in $\sum_i\|m_i\|_2$. In Lemma~\ref{lem:location} the inner tail costs $(1-2^{-(q-2)})^{-1}$. The decreasing part of the last series costs $(1-2^{-2(q-2)})^{-1}$ and its increasing part costs $(1-2^{-(4-q)})^{-1}$. These are proof factors, without a claim of optimal dependence as $q$ approaches two or four. For failure probability $\delta<1/2$, run an odd number $r\ge18\log(1/\delta)$ of independent copies and take the median. The chance of at least half failing is at most $\exp(-r/18)$ by Hoeffding. Corresponding batches can run in parallel, preserving the round bound.

\begin{figure}[!ht]\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\footnotesize]
\fill[blue!13] (0.000,162.000)--(0.000,163.621)--(0.000,165.241)--(0.000,166.862)--(0.000,168.482)--(0.000,170.103)--(0.000,171.723)--(0.000,173.344)--(0.000,174.964)--(0.000,176.585)--(0.000,178.205)--(0.000,179.826)--(0.000,181.446)--(0.000,183.067)--(0.000,184.688)--(0.000,186.308)--(0.000,187.929)--(0.000,189.549)--(0.000,191.170)--(0.000,192.790)--(0.000,194.411)--(0.000,196.031)--(0.000,197.652)--(0.000,199.272)--(0.000,200.893)--(0.000,202.513)--(0.000,204.134)--(0.000,205.754)--(0.000,207.375)--(0.000,208.996)--(0.000,210.616)--(0.000,212.237)--(0.000,213.857)--(102.667,213.857)--(103.899,212.237)--(105.191,210.616)--(106.549,208.996)--(107.977,207.375)--(109.481,205.754)--(111.067,204.134)--(112.741,202.513)--(114.513,200.893)--(116.389,199.272)--(118.381,197.652)--(120.498,196.031)--(122.754,194.411)--(125.161,192.790)--(127.736,191.170)--(130.498,189.549)--(133.467,187.929)--(136.667,186.308)--(140.126,184.688)--(143.878,183.067)--(147.961,181.446)--(152.421,179.826)--(157.312,178.205)--(162.701,176.585)--(168.667,174.964)--(175.308,173.344)--(182.747,171.723)--(191.135,170.103)--(200.667,168.482)--(211.593,166.862)--(224.246,165.241)--(239.067,163.621)--(256.667,162.000)--cycle;
\fill[orange!24] (256.667,162.000)--(239.067,163.621)--(224.246,165.241)--(211.593,166.862)--(200.667,168.482)--(191.135,170.103)--(182.747,171.723)--(175.308,173.344)--(168.667,174.964)--(162.701,176.585)--(157.312,178.205)--(152.421,179.826)--(147.961,181.446)--(143.878,183.067)--(140.126,184.688)--(136.667,186.308)--(133.467,187.929)--(130.498,189.549)--(127.736,191.170)--(125.161,192.790)--(122.754,194.411)--(120.498,196.031)--(118.381,197.652)--(116.389,199.272)--(114.513,200.893)--(112.741,202.513)--(111.067,204.134)--(109.481,205.754)--(107.977,207.375)--(106.549,208.996)--(105.191,210.616)--(103.899,212.237)--(102.667,213.857)--(154.000,213.857)--(155.848,212.237)--(157.787,210.616)--(159.824,208.996)--(161.966,207.375)--(164.221,205.754)--(166.600,204.134)--(169.112,202.513)--(171.769,200.893)--(174.584,199.272)--(177.571,197.652)--(180.747,196.031)--(184.130,194.411)--(187.742,192.790)--(191.605,191.170)--(195.747,189.549)--(200.200,187.929)--(205.000,186.308)--(210.189,184.688)--(215.817,183.067)--(221.941,181.446)--(228.631,179.826)--(235.968,178.205)--(244.051,176.585)--(253.000,174.964)--(262.962,173.344)--(274.120,171.723)--(286.702,170.103)--(301.000,168.482)--(317.390,166.862)--(336.368,165.241)--(358.600,163.621)--(385.000,162.000)--cycle;
\fill[clay!17] (385.000,162.000)--(358.600,163.621)--(336.368,165.241)--(317.390,166.862)--(301.000,168.482)--(286.702,170.103)--(274.120,171.723)--(262.962,173.344)--(253.000,174.964)--(244.051,176.585)--(235.968,178.205)--(228.631,179.826)--(221.941,181.446)--(215.817,183.067)--(210.189,184.688)--(205.000,186.308)--(200.200,187.929)--(195.747,189.549)--(191.605,191.170)--(187.742,192.790)--(184.130,194.411)--(180.747,196.031)--(177.571,197.652)--(174.584,199.272)--(171.769,200.893)--(169.112,202.513)--(166.600,204.134)--(164.221,205.754)--(161.966,207.375)--(159.824,208.996)--(157.787,210.616)--(155.848,212.237)--(154.000,213.857)--(385.000,213.857)--(385.000,212.237)--(385.000,210.616)--(385.000,208.996)--(385.000,207.375)--(385.000,205.754)--(385.000,204.134)--(385.000,202.513)--(385.000,200.893)--(385.000,199.272)--(385.000,197.652)--(385.000,196.031)--(385.000,194.411)--(385.000,192.790)--(385.000,191.170)--(385.000,189.549)--(385.000,187.929)--(385.000,186.308)--(385.000,184.688)--(385.000,183.067)--(385.000,181.446)--(385.000,179.826)--(385.000,178.205)--(385.000,176.585)--(385.000,174.964)--(385.000,173.344)--(385.000,171.723)--(385.000,170.103)--(385.000,168.482)--(385.000,166.862)--(385.000,165.241)--(385.000,163.621)--(385.000,162.000)--cycle;
\draw[navy,line width=.65pt] (256.667,162.000)--(239.067,163.621)--(224.246,165.241)--(211.593,166.862)--(200.667,168.482)--(191.135,170.103)--(182.747,171.723)--(175.308,173.344)--(168.667,174.964)--(162.701,176.585)--(157.312,178.205)--(152.421,179.826)--(147.961,181.446)--(143.878,183.067)--(140.126,184.688)--(136.667,186.308)--(133.467,187.929)--(130.498,189.549)--(127.736,191.170)--(125.161,192.790)--(122.754,194.411)--(120.498,196.031)--(118.381,197.652)--(116.389,199.272)--(114.513,200.893)--(112.741,202.513)--(111.067,204.134)--(109.481,205.754)--(107.977,207.375)--(106.549,208.996)--(105.191,210.616)--(103.899,212.237)--(102.667,213.857);
\draw[navy,line width=.65pt] (385.000,162.000)--(358.600,163.621)--(336.368,165.241)--(317.390,166.862)--(301.000,168.482)--(286.702,170.103)--(274.120,171.723)--(262.962,173.344)--(253.000,174.964)--(244.051,176.585)--(235.968,178.205)--(228.631,179.826)--(221.941,181.446)--(215.817,183.067)--(210.189,184.688)--(205.000,186.308)--(200.200,187.929)--(195.747,189.549)--(191.605,191.170)--(187.742,192.790)--(184.130,194.411)--(180.747,196.031)--(177.571,197.652)--(174.584,199.272)--(171.769,200.893)--(169.112,202.513)--(166.600,204.134)--(164.221,205.754)--(161.966,207.375)--(159.824,208.996)--(157.787,210.616)--(155.848,212.237)--(154.000,213.857);
\fill[blue!13] (0.000,213.857)--(0.000,216.018)--(0.000,218.179)--(0.000,220.339)--(0.000,222.500)--(0.000,224.661)--(0.000,226.821)--(0.000,228.982)--(0.000,231.143)--(0.000,233.304)--(0.000,235.464)--(0.000,237.625)--(0.000,239.786)--(0.000,241.946)--(0.000,244.107)--(0.000,246.268)--(0.000,248.429)--(0.000,250.589)--(0.000,252.750)--(0.000,254.911)--(0.000,257.071)--(0.000,259.232)--(0.000,261.393)--(0.000,263.554)--(0.000,265.714)--(0.000,267.875)--(0.000,270.036)--(0.000,272.196)--(0.000,274.357)--(0.000,276.518)--(0.000,278.679)--(0.000,280.839)--(0.000,283.000)--(77.000,283.000)--(77.407,280.839)--(77.828,278.679)--(78.262,276.518)--(78.711,274.357)--(79.175,272.196)--(79.655,270.036)--(80.152,267.875)--(80.667,265.714)--(81.200,263.554)--(81.753,261.393)--(82.327,259.232)--(82.923,257.071)--(83.542,254.911)--(84.187,252.750)--(84.857,250.589)--(85.556,248.429)--(86.284,246.268)--(87.043,244.107)--(87.837,241.946)--(88.667,239.786)--(89.535,237.625)--(90.444,235.464)--(91.398,233.304)--(92.400,231.143)--(93.453,228.982)--(94.561,226.821)--(95.730,224.661)--(96.963,222.500)--(98.267,220.339)--(99.647,218.179)--(101.111,216.018)--(102.667,213.857)--cycle;
\fill[orange!24] (102.667,213.857)--(101.111,216.018)--(99.647,218.179)--(98.267,220.339)--(96.963,222.500)--(95.730,224.661)--(94.561,226.821)--(93.453,228.982)--(92.400,231.143)--(91.398,233.304)--(90.444,235.464)--(89.535,237.625)--(88.667,239.786)--(87.837,241.946)--(87.043,244.107)--(86.284,246.268)--(85.556,248.429)--(84.857,250.589)--(84.187,252.750)--(83.542,254.911)--(82.923,257.071)--(82.327,259.232)--(81.753,261.393)--(81.200,263.554)--(80.667,265.714)--(80.152,267.875)--(79.655,270.036)--(79.175,272.196)--(78.711,274.357)--(78.262,276.518)--(77.828,278.679)--(77.407,280.839)--(77.000,283.000)--(102.667,283.000)--(103.481,280.839)--(104.323,278.679)--(105.191,276.518)--(106.089,274.357)--(107.017,272.196)--(107.977,270.036)--(108.971,267.875)--(110.000,265.714)--(111.067,263.554)--(112.173,261.393)--(113.321,259.232)--(114.513,257.071)--(115.752,254.911)--(117.040,252.750)--(118.381,250.589)--(119.778,248.429)--(121.234,246.268)--(122.754,244.107)--(124.341,241.946)--(126.000,239.786)--(127.736,237.625)--(129.556,235.464)--(131.463,233.304)--(133.467,231.143)--(135.573,228.982)--(137.789,226.821)--(140.126,224.661)--(142.593,222.500)--(145.200,220.339)--(147.961,218.179)--(150.889,216.018)--(154.000,213.857)--cycle;
\fill[pine!18] (154.000,213.857)--(150.889,216.018)--(147.961,218.179)--(145.200,220.339)--(142.593,222.500)--(140.126,224.661)--(137.789,226.821)--(135.573,228.982)--(133.467,231.143)--(131.463,233.304)--(129.556,235.464)--(127.736,237.625)--(126.000,239.786)--(124.341,241.946)--(122.754,244.107)--(121.234,246.268)--(119.778,248.429)--(118.381,250.589)--(117.040,252.750)--(115.752,254.911)--(114.513,257.071)--(113.321,259.232)--(112.173,261.393)--(111.067,263.554)--(110.000,265.714)--(108.971,267.875)--(107.977,270.036)--(107.017,272.196)--(106.089,274.357)--(105.191,276.518)--(104.323,278.679)--(103.481,280.839)--(102.667,283.000)--(385.000,283.000)--(385.000,280.839)--(385.000,278.679)--(385.000,276.518)--(385.000,274.357)--(385.000,272.196)--(385.000,270.036)--(385.000,267.875)--(385.000,265.714)--(385.000,263.554)--(385.000,261.393)--(385.000,259.232)--(385.000,257.071)--(385.000,254.911)--(385.000,252.750)--(385.000,250.589)--(385.000,248.429)--(385.000,246.268)--(385.000,244.107)--(385.000,241.946)--(385.000,239.786)--(385.000,237.625)--(385.000,235.464)--(385.000,233.304)--(385.000,231.143)--(385.000,228.982)--(385.000,226.821)--(385.000,224.661)--(385.000,222.500)--(385.000,220.339)--(385.000,218.179)--(385.000,216.018)--(385.000,213.857)--cycle;
\draw[navy,line width=.65pt] (102.667,213.857)--(101.111,216.018)--(99.647,218.179)--(98.267,220.339)--(96.963,222.500)--(95.730,224.661)--(94.561,226.821)--(93.453,228.982)--(92.400,231.143)--(91.398,233.304)--(90.444,235.464)--(89.535,237.625)--(88.667,239.786)--(87.837,241.946)--(87.043,244.107)--(86.284,246.268)--(85.556,248.429)--(84.857,250.589)--(84.187,252.750)--(83.542,254.911)--(82.923,257.071)--(82.327,259.232)--(81.753,261.393)--(81.200,263.554)--(80.667,265.714)--(80.152,267.875)--(79.655,270.036)--(79.175,272.196)--(78.711,274.357)--(78.262,276.518)--(77.828,278.679)--(77.407,280.839)--(77.000,283.000);
\draw[navy,line width=.65pt] (154.000,213.857)--(150.889,216.018)--(147.961,218.179)--(145.200,220.339)--(142.593,222.500)--(140.126,224.661)--(137.789,226.821)--(135.573,228.982)--(133.467,231.143)--(131.463,233.304)--(129.556,235.464)--(127.736,237.625)--(126.000,239.786)--(124.341,241.946)--(122.754,244.107)--(121.234,246.268)--(119.778,248.429)--(118.381,250.589)--(117.040,252.750)--(115.752,254.911)--(114.513,257.071)--(113.321,259.232)--(112.173,261.393)--(111.067,263.554)--(110.000,265.714)--(108.971,267.875)--(107.977,270.036)--(107.017,272.196)--(106.089,274.357)--(105.191,276.518)--(104.323,278.679)--(103.481,280.839)--(102.667,283.000);
\draw[graytext!60] (0.000,162.000) rectangle (385.000,283.000);
\draw[densely dashed,graytext!60] (0.000,213.857)--(385.000,213.857);
\node[navy] at (192.500,293.000) {\textbf{Fixed lists}};
\node[anchor=east,graytext] at (-1.000,162.000) {2.5};
\node[anchor=east,graytext] at (-1.000,179.286) {3};
\node[anchor=east,graytext] at (-1.000,213.857) {4};
\node[anchor=east,graytext] at (-1.000,248.429) {5};
\node[anchor=east,graytext] at (-1.000,283.000) {6};
\node[graytext] at (-23.000,222.500) {$q$};
\node[graytext] at (0.000,154.000) {0};
\node[graytext] at (25.667,154.000) {1};
\node[graytext] at (51.333,154.000) {2};
\node[graytext] at (77.000,154.000) {3};
\node[graytext] at (102.667,154.000) {4};
\node[graytext] at (128.333,154.000) {5};
\node[graytext] at (154.000,154.000) {6};
\node[graytext] at (179.667,154.000) {7};
\node[graytext] at (205.333,154.000) {8};
\node[graytext] at (231.000,154.000) {9};
\node[graytext] at (256.667,154.000) {10};
\node[graytext] at (282.333,154.000) {11};
\node[graytext] at (308.000,154.000) {12};
\node[graytext] at (333.667,154.000) {13};
\node[graytext] at (359.333,154.000) {14};
\node[graytext] at (385.000,154.000) {15};
\node[navy] at (42.350,244.971) {$2+2x/q$};
\node[navy] at (125.767,205.214) {$2\tau$};
\node[navy] at (282.333,244.971) {$1+x/2$};
\node[navy] at (302.867,193.114) {$(x+\tau)/2$};
\fill[blue!13] (0.000,8.000)--(0.000,9.621)--(0.000,11.241)--(0.000,12.862)--(0.000,14.482)--(0.000,16.103)--(0.000,17.723)--(0.000,19.344)--(0.000,20.964)--(0.000,22.585)--(0.000,24.205)--(0.000,25.826)--(0.000,27.446)--(0.000,29.067)--(0.000,30.688)--(0.000,32.308)--(0.000,33.929)--(0.000,35.549)--(0.000,37.170)--(0.000,38.790)--(0.000,40.411)--(0.000,42.031)--(0.000,43.652)--(0.000,45.272)--(0.000,46.893)--(0.000,48.513)--(0.000,50.134)--(0.000,51.754)--(0.000,53.375)--(0.000,54.996)--(0.000,56.616)--(0.000,58.237)--(0.000,59.857)--(51.333,59.857)--(51.029,58.237)--(50.717,56.616)--(50.398,54.996)--(50.071,53.375)--(49.736,51.754)--(49.392,50.134)--(49.040,48.513)--(48.678,46.893)--(48.307,45.272)--(47.926,43.652)--(47.535,42.031)--(47.133,40.411)--(46.720,38.790)--(46.296,37.170)--(45.859,35.549)--(45.410,33.929)--(44.948,32.308)--(44.472,30.688)--(43.982,29.067)--(43.476,27.446)--(42.955,25.826)--(42.418,24.205)--(41.863,22.585)--(41.290,20.964)--(40.698,19.344)--(40.086,17.723)--(39.453,16.103)--(38.798,14.482)--(38.120,12.862)--(37.418,11.241)--(36.689,9.621)--(35.933,8.000)--cycle;
\fill[orange!24] (35.933,8.000)--(36.689,9.621)--(37.418,11.241)--(38.120,12.862)--(38.798,14.482)--(39.453,16.103)--(40.086,17.723)--(40.698,19.344)--(41.290,20.964)--(41.863,22.585)--(42.418,24.205)--(42.955,25.826)--(43.476,27.446)--(43.982,29.067)--(44.472,30.688)--(44.948,32.308)--(45.410,33.929)--(45.859,35.549)--(46.296,37.170)--(46.720,38.790)--(47.133,40.411)--(47.535,42.031)--(47.926,43.652)--(48.307,45.272)--(48.678,46.893)--(49.040,48.513)--(49.392,50.134)--(49.736,51.754)--(50.071,53.375)--(50.398,54.996)--(50.717,56.616)--(51.029,58.237)--(51.333,59.857)--(51.333,59.857)--(51.949,58.237)--(52.596,56.616)--(53.275,54.996)--(53.989,53.375)--(54.740,51.754)--(55.533,50.134)--(56.371,48.513)--(57.256,46.893)--(58.195,45.272)--(59.190,43.652)--(60.249,42.031)--(61.377,40.411)--(62.581,38.790)--(63.868,37.170)--(65.249,35.549)--(66.733,33.929)--(68.333,32.308)--(70.063,30.688)--(71.939,29.067)--(73.980,27.446)--(76.210,25.826)--(78.656,24.205)--(81.350,22.585)--(84.333,20.964)--(87.654,19.344)--(91.373,17.723)--(95.567,16.103)--(100.333,14.482)--(105.797,12.862)--(112.123,11.241)--(119.533,9.621)--(128.333,8.000)--cycle;
\fill[clay!17] (128.333,8.000)--(119.533,9.621)--(112.123,11.241)--(105.797,12.862)--(100.333,14.482)--(95.567,16.103)--(91.373,17.723)--(87.654,19.344)--(84.333,20.964)--(81.350,22.585)--(78.656,24.205)--(76.210,25.826)--(73.980,27.446)--(71.939,29.067)--(70.063,30.688)--(68.333,32.308)--(66.733,33.929)--(65.249,35.549)--(63.868,37.170)--(62.581,38.790)--(61.377,40.411)--(60.249,42.031)--(59.190,43.652)--(58.195,45.272)--(57.256,46.893)--(56.371,48.513)--(55.533,50.134)--(54.740,51.754)--(53.989,53.375)--(53.275,54.996)--(52.596,56.616)--(51.949,58.237)--(51.333,59.857)--(51.333,59.857)--(52.565,58.237)--(53.858,56.616)--(55.216,54.996)--(56.644,53.375)--(58.147,51.754)--(59.733,50.134)--(61.408,48.513)--(63.179,46.893)--(65.056,45.272)--(67.048,43.652)--(69.165,42.031)--(71.420,40.411)--(73.828,38.790)--(76.403,37.170)--(79.165,35.549)--(82.133,33.929)--(85.333,32.308)--(88.793,30.688)--(92.545,29.067)--(96.627,27.446)--(101.087,25.826)--(105.978,24.205)--(111.367,22.585)--(117.333,20.964)--(123.975,19.344)--(131.413,17.723)--(139.801,16.103)--(149.333,14.482)--(160.260,12.862)--(172.912,11.241)--(187.733,9.621)--(205.333,8.000)--cycle;
\fill[pine!18] (205.333,8.000)--(187.733,9.621)--(172.912,11.241)--(160.260,12.862)--(149.333,14.482)--(139.801,16.103)--(131.413,17.723)--(123.975,19.344)--(117.333,20.964)--(111.367,22.585)--(105.978,24.205)--(101.087,25.826)--(96.627,27.446)--(92.545,29.067)--(88.793,30.688)--(85.333,32.308)--(82.133,33.929)--(79.165,35.549)--(76.403,37.170)--(73.828,38.790)--(71.420,40.411)--(69.165,42.031)--(67.048,43.652)--(65.056,45.272)--(63.179,46.893)--(61.408,48.513)--(59.733,50.134)--(58.147,51.754)--(56.644,53.375)--(55.216,54.996)--(53.858,56.616)--(52.565,58.237)--(51.333,59.857)--(385.000,59.857)--(385.000,58.237)--(385.000,56.616)--(385.000,54.996)--(385.000,53.375)--(385.000,51.754)--(385.000,50.134)--(385.000,48.513)--(385.000,46.893)--(385.000,45.272)--(385.000,43.652)--(385.000,42.031)--(385.000,40.411)--(385.000,38.790)--(385.000,37.170)--(385.000,35.549)--(385.000,33.929)--(385.000,32.308)--(385.000,30.688)--(385.000,29.067)--(385.000,27.446)--(385.000,25.826)--(385.000,24.205)--(385.000,22.585)--(385.000,20.964)--(385.000,19.344)--(385.000,17.723)--(385.000,16.103)--(385.000,14.482)--(385.000,12.862)--(385.000,11.241)--(385.000,9.621)--(385.000,8.000)--cycle;
\fill[blue!13] (0.000,59.857)--(0.000,62.018)--(0.000,64.179)--(0.000,66.339)--(0.000,68.500)--(0.000,70.661)--(0.000,72.821)--(0.000,74.982)--(0.000,77.143)--(0.000,79.304)--(0.000,81.464)--(0.000,83.625)--(0.000,85.786)--(0.000,87.946)--(0.000,90.107)--(0.000,92.268)--(0.000,94.429)--(0.000,96.589)--(0.000,98.750)--(0.000,100.911)--(0.000,103.071)--(0.000,105.232)--(0.000,107.393)--(0.000,109.554)--(0.000,111.714)--(0.000,113.875)--(0.000,116.036)--(0.000,118.196)--(0.000,120.357)--(0.000,122.518)--(0.000,124.679)--(0.000,126.839)--(0.000,129.000)--(51.333,129.000)--(51.333,126.839)--(51.333,124.679)--(51.333,122.518)--(51.333,120.357)--(51.333,118.196)--(51.333,116.036)--(51.333,113.875)--(51.333,111.714)--(51.333,109.554)--(51.333,107.393)--(51.333,105.232)--(51.333,103.071)--(51.333,100.911)--(51.333,98.750)--(51.333,96.589)--(51.333,94.429)--(51.333,92.268)--(51.333,90.107)--(51.333,87.946)--(51.333,85.786)--(51.333,83.625)--(51.333,81.464)--(51.333,79.304)--(51.333,77.143)--(51.333,74.982)--(51.333,72.821)--(51.333,70.661)--(51.333,68.500)--(51.333,66.339)--(51.333,64.179)--(51.333,62.018)--(51.333,59.857)--cycle;
\fill[pine!18] (51.333,59.857)--(51.333,62.018)--(51.333,64.179)--(51.333,66.339)--(51.333,68.500)--(51.333,70.661)--(51.333,72.821)--(51.333,74.982)--(51.333,77.143)--(51.333,79.304)--(51.333,81.464)--(51.333,83.625)--(51.333,85.786)--(51.333,87.946)--(51.333,90.107)--(51.333,92.268)--(51.333,94.429)--(51.333,96.589)--(51.333,98.750)--(51.333,100.911)--(51.333,103.071)--(51.333,105.232)--(51.333,107.393)--(51.333,109.554)--(51.333,111.714)--(51.333,113.875)--(51.333,116.036)--(51.333,118.196)--(51.333,120.357)--(51.333,122.518)--(51.333,124.679)--(51.333,126.839)--(51.333,129.000)--(385.000,129.000)--(385.000,126.839)--(385.000,124.679)--(385.000,122.518)--(385.000,120.357)--(385.000,118.196)--(385.000,116.036)--(385.000,113.875)--(385.000,111.714)--(385.000,109.554)--(385.000,107.393)--(385.000,105.232)--(385.000,103.071)--(385.000,100.911)--(385.000,98.750)--(385.000,96.589)--(385.000,94.429)--(385.000,92.268)--(385.000,90.107)--(385.000,87.946)--(385.000,85.786)--(385.000,83.625)--(385.000,81.464)--(385.000,79.304)--(385.000,77.143)--(385.000,74.982)--(385.000,72.821)--(385.000,70.661)--(385.000,68.500)--(385.000,66.339)--(385.000,64.179)--(385.000,62.018)--(385.000,59.857)--cycle;
\draw[navy,line width=.65pt] (35.933,8.000)--(36.689,9.621)--(37.418,11.241)--(38.120,12.862)--(38.798,14.482)--(39.453,16.103)--(40.086,17.723)--(40.698,19.344)--(41.290,20.964)--(41.863,22.585)--(42.418,24.205)--(42.955,25.826)--(43.476,27.446)--(43.982,29.067)--(44.472,30.688)--(44.948,32.308)--(45.410,33.929)--(45.859,35.549)--(46.296,37.170)--(46.720,38.790)--(47.133,40.411)--(47.535,42.031)--(47.926,43.652)--(48.307,45.272)--(48.678,46.893)--(49.040,48.513)--(49.392,50.134)--(49.736,51.754)--(50.071,53.375)--(50.398,54.996)--(50.717,56.616)--(51.029,58.237)--(51.333,59.857);
\draw[navy,line width=.65pt] (128.333,8.000)--(119.533,9.621)--(112.123,11.241)--(105.797,12.862)--(100.333,14.482)--(95.567,16.103)--(91.373,17.723)--(87.654,19.344)--(84.333,20.964)--(81.350,22.585)--(78.656,24.205)--(76.210,25.826)--(73.980,27.446)--(71.939,29.067)--(70.063,30.688)--(68.333,32.308)--(66.733,33.929)--(65.249,35.549)--(63.868,37.170)--(62.581,38.790)--(61.377,40.411)--(60.249,42.031)--(59.190,43.652)--(58.195,45.272)--(57.256,46.893)--(56.371,48.513)--(55.533,50.134)--(54.740,51.754)--(53.989,53.375)--(53.275,54.996)--(52.596,56.616)--(51.949,58.237)--(51.333,59.857);
\draw[navy,line width=.65pt] (205.333,8.000)--(187.733,9.621)--(172.912,11.241)--(160.260,12.862)--(149.333,14.482)--(139.801,16.103)--(131.413,17.723)--(123.975,19.344)--(117.333,20.964)--(111.367,22.585)--(105.978,24.205)--(101.087,25.826)--(96.627,27.446)--(92.545,29.067)--(88.793,30.688)--(85.333,32.308)--(82.133,33.929)--(79.165,35.549)--(76.403,37.170)--(73.828,38.790)--(71.420,40.411)--(69.165,42.031)--(67.048,43.652)--(65.056,45.272)--(63.179,46.893)--(61.408,48.513)--(59.733,50.134)--(58.147,51.754)--(56.644,53.375)--(55.216,54.996)--(53.858,56.616)--(52.565,58.237)--(51.333,59.857);
\draw[navy,line width=.65pt] (51.333,59.857)--(51.333,62.018)--(51.333,64.179)--(51.333,66.339)--(51.333,68.500)--(51.333,70.661)--(51.333,72.821)--(51.333,74.982)--(51.333,77.143)--(51.333,79.304)--(51.333,81.464)--(51.333,83.625)--(51.333,85.786)--(51.333,87.946)--(51.333,90.107)--(51.333,92.268)--(51.333,94.429)--(51.333,96.589)--(51.333,98.750)--(51.333,100.911)--(51.333,103.071)--(51.333,105.232)--(51.333,107.393)--(51.333,109.554)--(51.333,111.714)--(51.333,113.875)--(51.333,116.036)--(51.333,118.196)--(51.333,120.357)--(51.333,122.518)--(51.333,124.679)--(51.333,126.839)--(51.333,129.000);
\draw[graytext!60] (0.000,8.000) rectangle (385.000,129.000);
\draw[densely dashed,graytext!60] (0.000,59.857)--(385.000,59.857);
\node[navy] at (192.500,139.000) {\textbf{Adaptive choices}};
\node[anchor=east,graytext] at (-1.000,8.000) {2.5};
\node[anchor=east,graytext] at (-1.000,25.286) {3};
\node[anchor=east,graytext] at (-1.000,59.857) {4};
\node[anchor=east,graytext] at (-1.000,94.429) {5};
\node[anchor=east,graytext] at (-1.000,129.000) {6};
\node[graytext] at (-23.000,68.500) {$q$};
\node[graytext] at (0.000,0.000) {0};
\node[graytext] at (25.667,0.000) {1};
\node[graytext] at (51.333,0.000) {2};
\node[graytext] at (77.000,0.000) {3};
\node[graytext] at (102.667,0.000) {4};
\node[graytext] at (128.333,0.000) {5};
\node[graytext] at (154.000,0.000) {6};
\node[graytext] at (179.667,0.000) {7};
\node[graytext] at (205.333,0.000) {8};
\node[graytext] at (231.000,0.000) {9};
\node[graytext] at (256.667,0.000) {10};
\node[graytext] at (282.333,0.000) {11};
\node[graytext] at (308.000,0.000) {12};
\node[graytext] at (333.667,0.000) {13};
\node[graytext] at (359.333,0.000) {14};
\node[graytext] at (385.000,0.000) {15};
\node[navy] at (23.613,89.243) {$2$};
\node[navy] at (66.220,14.569) {$\lambda(1+x)$};
\node[navy] at (127.820,13.877) {$\tau$};
\node[navy] at (279.767,84.057) {$1+x/2$};
\node[graytext] at (192.500,-16.000) {$x=\log_{1/\varepsilon} h$};
\end{tikzpicture}
\caption{Powers of $1/\ee$ in the two label budgets for $k\ge h\ee^{-\tau}$. Each region gives its dominant exponent. Here $\tau=q/(q-2)$ and $\lambda=\tau/(1+\tau)$. The dashed line marks the fourth moment. A smaller adaptive power gives a polynomial saving. The plots suppress logarithms and constants.}\label{fig:powers}
\end{figure}

\subsection{Context and division of credit}

The positive kernel for distinct positions of a fresh fit was obtained in~\cite{cost}. The one-dimensional conditional-label result, diagonal estimates, leverage proposal, product truncation for passive labels, sign-axis construction and baseline conditional lower bounds come from~\cite{labels}. We give the arguments needed for this paper. The revised comparison in~\cite{labels} includes these chosen-label proofs and the pool transfer below for completeness. The shared bounds are a single result. An exact expectation of a function of a row, as in~\cite{cost}, and a bounded statistical query with tolerance, as in~\cite{prec}, provide different information from a fresh conditional draw. Active statistical queries~\cite{active} and comparisons among query arities~\cite{wise} provide further context for this distinction.

Kong and Valiant~\cite{kong} study estimation of population learnability. Bogdanov and Taschin~\cite{bog} estimate the squared first Fourier projection of a real function on the Boolean cube. Under a fourth-moment condition their Table~1 gives a nearly dimension-independent query bound and a sharp random-sample bound of order $\ee^{-2}+\sqrt d/\ee$. Correlated queries are crucial there. Our fixed-list lower bound allows all such choices. The operator we estimate arises from a finite random batch on an arbitrary input law. In particular the Boolean noise operator used for first-degree Fourier weights is unavailable in general. Chen and Price~\cite{chen} study the labels needed for learning a predictor. Kossen et al.~\cite{koss} use active testing for model evaluation. Importance sampling using an estimated influence is established, for example in Ting and Brochu~\cite{ting}. Here we give finite-sample bounds for two different pilot proposals even when the conditional second moments are unknown and unbounded.

The cross term in our hard designs is the Forrelation statistic of Aaronson and Ambainis~\cite{aa}. Estimation by cross-products and the query complexity of this statistic have an extensive literature~\cite{bs,bggs}. In particular, Amidi~\cite{amidi}, Lemmas B.2--B.4, gives a sharp Gaussian transcript comparison, and at fixed accuracy separates adaptive and simultaneous sign queries for flat orthogonal pairings. We use that comparison with a small covariance and restate its proof. The sign prior below uses a smooth randomized conversion of the Gaussian coordinates. We require a signal at a shrinking accuracy, a fixed population cross moment and an exact representation in terms of a random empirical optimum. A sharp fixed-accuracy simulation for sign tables of order $m$ does not directly give an upper bound in terms of $h$ when the number of inputs is unrestricted and repeated labels are noisy.

\section{Reducing the experiment to a bounded kernel}\label{s:reduce}

For the $k$-row design let $H$ be the orthogonal projector onto its column space. Define
\[
 a_x=\E[H_{11}\mid X_1=x],\quad
 K_{xz}=(k-1)\sqrt{p_xp_z}\,\E[H_{12}\mid X_1=x,X_2=z],\quad
 v_x=\sqrt{p_x}\E[e\mid X=x].
\]
All but $v$ are known. The basic identity from~\cite{cost,labels} is
\begin{align}
 R_k&=1-D_0-Q,\qquad D_0=\E[a_X e^2],\qquad Q=v^\T K v,\label{e:identity}\\
 0&\preceq K\preceq I,\quad t=\tr K\le h,\quad
 0\le a_x\le1,\quad \E a_X\le h/k.\label{e:kernel}
\end{align}
Indeed after subtracting the population fit the empirical gain against zero is $\mathbf e^\T H\mathbf e/k$. Conditional independence gives \eqref{e:identity}. Applying the projector inequality to arbitrary deterministic row values $u_x/\sqrt{p_x}$ gives $\diag(a)+K\preceq I$. The average leverage is the expected rank divided by $k$.

For positivity, fix the other $k-2$ rows and regularize with
$G=(\delta I+\sum_{i=3}^k X_i X_i^\T)^{-1}$, $\delta>0$. Set $s=x^\T Gx$, $r=z^\T Gz$, $c=x^\T Gz$. The rank-two update gives the regularized cross entry
\[
 \frac{c}{(1+s)(1+r)-c^2}
 =\sum_{j\ge0}\frac{c^{2j+1}}{(1+s)^{j+1}(1+r)^{j+1}} .
\]
Each summand is a positive kernel by tensor powers. The series converges since $c^2\le sr$. At $x=z$ this entry is $s/(1+2s)\le1/2$, and is at most the single-row leverage $s/(1+s)$ with the same background. Taking the trace after averaging and rescaling thus gives at most both $(k-1)/2$ and the expected sum of regularized leverages on $k-1$ rows, which is at most $d$. Let $\delta$ decrease to zero to recover $H$.

\smallhead{The diagonal.}
As in~\cite{labels}, put $s=\min(q/2,2)$, $\nu=s/(s-1)$ and $Z_{\rm lev}=\sum_xp_x a_x^\nu\le h/k$. If $Z_{\rm lev}=0$ the diagonal term vanishes. Otherwise choose $x$ in proportion to $p_x a_x^\nu$ and report $Z_{\rm lev} a_x^{1-\nu}e^2$. This has mean $D_0$ and absolute $s$th moment at most $2Z_{\rm lev}^{s-1}$. A variable with this moment bounded by $M$ can be estimated to accuracy $\ee$ at any fixed confidence with $O_s(1+M^{1/(s-1)}\ee^{-\nu})$ draws. Discard magnitudes above $(2M/\ee)^{1/(s-1)}$ to give bias at most $\ee/2$, then apply Chebyshev using the second moment bound $M(2M/\ee)^{(2-s)/(s-1)}$. Thus $O_q(1+\ee^{-2}+D)$ labels suffice. All diagonal labels can be requested in the first round.

\smallhead{Changing the reference distribution.}
If $t=0$ then $Q=0$. Otherwise combine the proposal of~\cite{labels} with the change of variables
\begin{equation}\label{e:tilt}
 b_x=\tfrac12(p_x+K_{xx}/t),\qquad
 Z=\sqrt{p_X/b_X}\,e,\qquad C(x,z)=K_{xz}/\sqrt{b_x b_z}.
\end{equation}
Hereafter $\E_b$ draws an input according to $b$ and then its original conditional label. The integral operator $C$ on $L^2(b)$ is a positive contraction by the isometry $u\mapsto(\sqrt{b_x}u(x))_x$. Its trace is $t$. We have
\begin{align}
 \E_b Z^2&=1,\qquad \E_b|Z|^q\le 2^{q/2},\qquad
 Q=\E_b[ZZ'C(X,X')],\label{e:new}\\
 |C(x,z)|&\le2h,\qquad
 \sum_z b_z C(x,z)^2\le C(x,x)\le2h,\qquad
 \sum_{xz} b_xb_z C(x,z)^2\le h.\label{e:row}
\end{align}
Primes denote independent copies. These follow from $p_x/b_x\le2$, $K^2\preceq K$ and positivity. Write $s_x=\E[Z^2\mid x]$, $g(x)=\E_b[C(x,X)Z]$. Then $\|g\|_{L^2(b)}\le1$. Any density $w$ with $\sum b_xw(x)=1$ may be used to choose the input. The label still determines $Z$ via \eqref{e:tilt}, even when the input is drawn from $bw$.

\section{One batch of chosen inputs}\label{s:fixed}

Here and in later bounds, $\lesssim_q$ allows a constant depending only on $q$. Accuracy and failure probabilities for component estimates can be reduced by fixed factors. The average $U$ of a symmetric function $f(A_i,A_j)$ over unordered pairs among $n\ge2$ iid observations satisfies
\begin{equation}\label{e:var}
 \Va(U)\le \frac4n\E f_1(A)^2+\frac{2}{n(n-1)}\E f(A,A')^2,\qquad
 f_1(A)=\E[f(A,A')\mid A].
\end{equation}
It follows by counting intersections of pairs, since disjoint pairs have zero covariance and pairs sharing one index have covariance $\Va(f_1)$.

Let $j(Z)=0$ for $|Z|\le1$, and $j(Z)=i$ for $2^{i-1}<|Z|\le2^i$, $i\ge1$. Write $U_i=2^i$ and $\alpha=(q-2)/2$. Take an integer $J$ with $2^J$ within a factor two of a sufficiently large constant times $\ee^{-1/\alpha}$. Under independent inputs from $b$, use
\[
 f=ZZ'C(X,X')\one\{j(Z)+j(Z')\le J\}.
\]
For $m_i(x)=\E[Z\one\{j(Z)=i\}\mid x]$ let $g_i=Cm_i$. In this section all function norms are with respect to $b$. Conditional Jensen gives
\begin{equation}\label{e:bands}
 \sum_i U_i^{2\alpha}\|m_i\|_2^2\lesssim_q1 .
\end{equation}
The bias is at most $\sum_{i+j>J}\|m_i\|_2\|m_j\|_2\lesssim_q 2^{-\alpha J}$, by Cauchy--Schwarz on each fixed sum of indices using \eqref{e:bands}. This is the product cutoff from~\cite{labels} applied after \eqref{e:tilt}.

For the first projection, let $G=\sum_i |g_i|$. Then $\|G\|_2\lesssim_q1$ and $\|G\|_\infty\lesssim_q\sqrt h$ by \eqref{e:row} and $\sum_i\|m_i\|_2\lesssim_q1$. Consequently
\[
 \E_b f_1^2\le\E_b[Z^2 G^2]\lesssim_q
 (\E_b G^{2\tau})^{1/\tau}\lesssim_q h^{2/q}.
\]
Also $|f_1|\le 2^J G$, so $\E_b f_1^2\lesssim_q 2^{2J}$. The smaller bound divided by $\ee^2$ yields the first minimum in \eqref{e:fixed}.

For the repeated pair put $s=\min(2,q/2)$ and $a(x)=\E[|Z|^s\mid x]$. Since $|ZZ'|\le 2^J$ on retained pairs,
\begin{align}
 \E_b f^2
 &\le 2^{(2-s)J}\sum_{xz} b_x b_z C(x,z)^2 a(x)a(z)\nonumber\\
 &\le 2^{(2-s)J}\sum_x b_x C(x,x)a(x)^2
 \lesssim_q h\, 2^{(2-s)J}.\label{e:repeat}
\end{align}
We used $2ab\le a^2+b^2$ and $2s\le q$. There is a second bound that becomes essential in small dimension. By \eqref{e:row} and independence,
\[
 \E_b f^2\le 4h^2\,\E_b Z^2\,\E_b (Z')^2=4h^2.
\]
Taking the square root of the smaller of this bound and \eqref{e:repeat}, then dividing by $\ee$, gives the last minimum in \eqref{e:fixed}. This proves the fixed upper bound. For Corollary~\ref{co:sign}, $s_x\le4$ after tilting. The raw pair has first and second terms bounded in second moment by $4$ and $16h$, respectively.

\begin{remark}[Why the dimension cap matters]\label{rm:cap}
Consider $q=5/2$, $\tau=5$, $d=h=1$ and $k=\lceil\ee^{-5}\rceil$, so $D\le1$. Retaining only the $\sqrt h\,\ee^{-\max(1,\tau/2)}$ branch in the last term of \eqref{e:fixed} would predict a necessary cost of order $\ee^{-5/2}$. In fact $|C|\le2$ and the raw pair has second moment at most four. Averaging $O(\ee^{-2})$ independent pairs therefore suffices for $Q$, and the diagonal needs only a bounded number of labels. Both designs can be fixed before observing any labels. The universal lower bound in Section~\ref{s:simple} gives the matching $\Omega(\ee^{-2})$. The same issue occurs for every $2<q<8/3$ by taking $k=\lceil\ee^{-\tau}\rceil$, since then $\tau/2>2$.
\end{remark}

\section{Using labels to choose a second design}\label{s:pilot}

The difficulty in \eqref{e:var} can come from a large value of $g$ where conditional responses are themselves large. A random batch can locate influential rows well enough to control this cost, even if the estimated $g$ has poor overall accuracy. We first isolate a general device that will also be used for heavier tails.

\begin{lemma}[Sampling from an estimated direction]\label{lem:gradient}
Let $w\ge1/2$ be a density relative to $b$. Define
\[
 M(w)=\sum_{xz} b_x b_z C(x,z)^2\frac{s_xs_z}{w(x)w(z)} .
\]
Given $w$, two batches of $n\ge2$ labels each give an unbiased estimator of $Q$ with mean squared error at most
\[
 C_0\left(\frac1n+\frac{h+M(w)}{n^2}\right)
\]
for an absolute constant $C_0$. The procedure requires no knowledge of $s_x$.
\end{lemma}
\begin{proof}
Use $n$ inputs from $bw$ to form
\[
 \widehat g(x)=\frac1n\sum_{i=1}^n C(x,X_i)Z_i/w(X_i),\qquad
 T=\sum_x b_x\widehat g(x)^2.
\]
The estimate is unbiased pointwise. By independence and \eqref{e:row},
\begin{align}
 \E T&\le1+4h/n,\label{e:energy}\\
 \E\sum_x b_x\frac{s_x}{w(x)}(\widehat g(x)-g(x))^2
 &\le M(w)/n.\label{e:weighted}
\end{align}
Choose the next $n$ inputs independently with density
$w'=\tfrac12(w+\widehat g^2/T)$ relative to $b$, taking $w'=w$ if $T=0$. On this new batch use the raw pair with importance weights
\[
 f=\frac{ZZ'C(X,X')}{w'(X)w'(X')}.
\]
Conditional on the pilot its expectation is $Q$ and its second moment is at most $4M(w)$. Its first projection is $Zg(X)/w'(X)$, whose conditional second moment satisfies
\[
 \sum_x b_x\frac{s_x g(x)^2}{w'(x)}
 \le 4T+4\sum_x b_x\frac{s_x}{w(x)}(g(x)-\widehat g(x))^2 .
\]
Use $g^2\le2\widehat g^2+2(g-\widehat g)^2$ and $\sum b_xs_x=1$. Average \eqref{e:var} using \eqref{e:energy}--\eqref{e:weighted}. The conditional expectation being constant, there is no additional variance term.
\end{proof}

For $q\ge4$ take $w=1$. Inequality \eqref{e:repeat} for the raw pair gives $M(1)\lesssim_q h$. The upper bound in \eqref{e:adapt} follows for this regime. The first and second batches each require $O_q(\ee^{-2}+\sqrt h/\ee)$ labels. They suffice even though the first batch alone need not approximate the vector $g$ in $L^2$ to constant accuracy.

\section{Two estimates for heavier tails}\label{s:heavy}

Assume $2<q<4$. We prove the two terms inside the minimum in $F$ using different procedures. One orders the two responses in the analysis of a product cutoff. The other uses an initial batch to locate concentrations of large conditional moments.

\subsection{Assigning the larger response to the second sample}

For indices $i=j(Z)$ and $j=j(Z')$ define an ordered kernel
\[
 f^{\to}=ZZ'C(X,X')\one\{i+j\le J\}
            (2\one\{i<j\}+\one\{i=j\}).
\]
Under independent $b$ sampling it has the same expectation as the truncated symmetric kernel in Section~\ref{s:fixed}. Its first projection vanishes unless $i\le J/2$. Conditional on level $i$ it equals $Z$ times a sum of the $g_j$ for $i\le j\le J-i$ with coefficients at most two. The $L^2(b)$ norm of that sum is at most $C_q 2^{-\alpha i}$ by \eqref{e:bands}. Therefore
\begin{equation}\label{e:tri}
 \E_b[(f^{\to}_1)^2]\lesssim_q
 \sum_{i\le J/2}2^{(4-q)i}\lesssim_q \ee^{-(4-q)/(q-2)}=\ee^{2-\tau}.
\end{equation}
The second side will use a different sampling law, so we do not need a corresponding bound for its unconditional projection.

Take $n$ first-round labels from $b$. For $0\le l\le J$ define
\[
 G_l(x)=\frac1n\sum_{a=1}^n C(x,X_a)Z_a\one\{j(Z_a)\le l\},
 \quad G_{-1}=0,\quad A(x)=\max_{-1\le l\le J}|G_l(x)|.
\]
We claim
\begin{equation}\label{e:max}
 \E T\lesssim_q 1+h/n,\qquad T=\sum_x b_x A(x)^2 .
\end{equation}
For the deterministic means, $\|\max_l|\E G_l|\|_2\le\sum_i\|g_i\|_2\lesssim_q1$. For fluctuations at a fixed $x$, introduce independent copies of the first sample and use Jensen to replace the means by the copy averages inside the expected squared maximum. The difference is unchanged in law on multiplying each paired summand by an independent fair sign. The triangle inequality and symmetry between the two samples now bound the result by four times
\[
 \frac1{n^2}\E\max_l\left|\sum_a\sigma_a C(x,X_a)Z_a\one\{j(Z_a)\le l\}\right|^2.
\]
Given the observations these are partial sums of independent signed terms sorted by level. The $L^2$ maximal inequality for martingales bounds this expression by $4\E_b[C(x,X)^2 Z^2]/n$. Summing over $x$ gives \eqref{e:max} by \eqref{e:row}.

For a candidate second label at $x$ with level $j\le J$, averaging $f^{\to}$ over the first sample gives $Z'$ times
\[
 B_j(x)=G_{\min(j,J-j)}(x)+G_{\min(j-1,J-j)}(x).
\]
Set $B_j=0$ above $J$. Draw $n$ new labels with density $w=\tfrac12(1+A^2/T)$, taking $w=1$ if $T=0$. Report the average of $Z'B_j(X')/w(X')$. The input choice requires no advance knowledge of the response level. Conditional on the first sample, the expectation is the empirical average of $f^{\to}_1$, and the single-draw second moment is bounded by $8T$ since $|B_j|\le2A$. By total variance, \eqref{e:tri} and \eqref{e:max}, the variance is at most
\[
 C_q(\ee^{2-\tau}/n+h/n^2).
\]
Including the truncation bias, $O_q(\ee^{-\tau}+\sqrt h/\ee)$ labels suffice in two rounds.

\subsection{Sampling where the squared kernel meets rare responses}

We next give a preliminary sampling distribution for use in Lemma~\ref{lem:gradient}. A large response at $x$ is evidence that another row $z$ with a large $C(x,z)^2$ may contribute to pair variance. We exploit this information without knowing conditional moments.

\begin{lemma}[Changing the pair variance]\label{lem:location}
For $2<q<4$, from $n$ samples drawn according to $b$ one can form a density $w\ge1/2$ such that, with probability at least $19/20$,
\[
 M(w)\lesssim_q h+h^2 n^{4/q-2}.
\]
\end{lemma}
\begin{proof}
Set
\[
 r(x)=1+\frac1{2hn}\sum_{a=1}^n C(x,X_a)^2 |Z_a|^q,\quad
 T=\sum_x b_x r(x),\quad w=\tfrac12(1+r/T).
\]
By \eqref{e:row}, $\E T\le1+\E_b|Z|^q\lesssim_q1$. We show that $\E M(r)\lesssim_q h+h^2 n^{4/q-2}$, using the formula for $M$ also for unnormalized weights. Markov's inequality for $T$ and $M(r)$ separately and $M(w)\le4T^2 M(r)$ then give the claim.

At a fixed $x$ and band $i$, let
\[
 F_i(x)=\E_b[C(x,X)^2\one\{j(Z)=i\}].
\]
From \eqref{e:row}, $F_i\le 2h$ and $F_i\lesssim_q h^2 U_i^{-q}$. A further bound is
\begin{equation}\label{e:retain}
 \E\frac{F_i(x)}{r(x)}
 \lesssim_q h U_i^{-q}+h^2\min\{1/n,U_i^{-q}\}.
\end{equation}
For $i=0$ the first term suffices. For $i\ge1$ the variables $C(x,X_a)^2\one\{j(Z_a)=i\}/(4h^2)$ belong to $[0,1]$ with common mean $F_i/(4h^2)$. The probability that their average is less than half its mean is at most $\exp(-c n F_i/h^2)$ by the multiplicative lower-tail bound. This bound follows by applying Markov's inequality to the exponential of minus the sum and using $e^{-u}\le1-(1-e^{-1})u$ on $[0,1]$. Outside the exception, $r(x)\ge c_q U_i^q F_i/h$. The exceptional contribution is at most $F_i\exp(-c n F_i/h^2)\lesssim h^2/n$. Combining with the direct bound $F_i\lesssim_q h^2 U_i^{-q}$ proves \eqref{e:retain}.

In the sum for $M(r)$, order the levels of the two independent response variables as $i\le j$, allowing a factor two for the two orders. Keep only the denominator $r(x)$ at the input with level $j$, dropping the other since $r\ge1$. The integral on the level-$i$ side is bounded by $U_i^2 F_i(x)$. The level-$j$ side contributes second moment at most $C_q U_j^{2-q}$ after applying the uniform estimate \eqref{e:retain}. Hence
\begin{align*}
 \E M(r)
 &\lesssim_q \sum_{i\ge0}U_i^2
  \sum_{j\ge i}U_j^{2-q}
  \left(hU_i^{-q}+h^2\min\{1/n,U_i^{-q}\}\right)\\
 &\lesssim_q h\sum_i U_i^{4-2q}+
 h^2\sum_i U_i^{4-q}\min\{1/n,U_i^{-q}\}
 \lesssim_q h+h^2 n^{4/q-2}.
\end{align*}
Split the last series at $U_i=n^{1/q}$. Its two tails are geometric since $2<q<4$.
\end{proof}

Use this first batch, then the two batches of Lemma~\ref{lem:gradient}. Conditional on a successful initial design, the mean squared error is at most a constant times
\[
 n^{-1}+h/n^2+h^2 n^{4/q-4}.
\]
Thus $O_q(\ee^{-2}+\sqrt h/\ee+(h/\ee)^\lambda)$ labels suffice. The initial design fails with probability at most $1/20$. With large enough constants, the conditional failure and diagonal estimation failure sum to less than $1/4$. Choosing the cheaper of the two constructions using only the known parameters proves the adaptive upper bound. The crossing of the two extra costs occurs at $h=\ee^{-\tau}$.

\subsection{A condition that removes the preliminary round}\label{s:skip}

For $2<q<4$ there is a public sufficient condition for a two-round bound. Define
\[
 \Gamma_q=\sup_{\substack{u\ge0\\ \sum b_xu_x^{q/2}\le1}}
          \sum_{x,z} b_xb_z C(x,z)^2u_xu_z .
\]
Since $\sum b_x s_x^{q/2}\le 2^{q/2}$, $M(1)\le4\Gamma_q$. Thus Lemma~\ref{lem:gradient} gives a two-round cost
\[
 O_q\left(D+\ee^{-2}+\frac{\sqrt{h+\Gamma_q}}{\ee}\right).
\]
This follows directly by taking $w=1$ and including the diagonal. In particular $\max|C|\lesssim\sqrt h$ suffices for $\Gamma_q=O(h)$ by H\"older. This covers some heavy-tailed responses without searching for the high-moment locations. It need not hold on the lower designs. A diagonal integral operator on $h$ equiprobable points with $C(x,x)=h$ already has $\Gamma_q\ge h^{4/q}$ by putting all the mass of $u$ on one point. A large value of $\Gamma_q$ alone does not prove that three rounds are necessary.

\smallhead{Why deleting the small scores can fail.}
Even an oracle that knows the exact coordinate means in \eqref{e:axes} cannot generally discard the smaller ones. Take sign means $u_1=1/2$ and $u_i=1/4$ for the other $m-1$ axes. Keeping only the largest loses $\gamma(m-1)/(16m)$ of the interaction, bounded away from zero as $m$ grows. With positive inclusion probabilities a second observation with conditional signal $Zg(X)$ and sampling density $w$ has importance-weighted second moment $\sum b_x s_x g(x)^2/w(x)$. By Cauchy--Schwarz its minimum for known moments is $(\sum b_x\sqrt{s_x}|g(x)|)^2$, attained by normalizing $\sqrt{s_x}|g(x)|$ on its nonzero support. With positive constant $s_x$ and $|g(x)|$ any nonuniform allocation only increases that moment. These calculations obstruct a simple threshold or more extreme tilt. They do not preclude a different estimator exploiting a flat orthogonal pairing or a control variate.

\section{Three lower bounds that survive adaptation}\label{s:simple}

In all lower bounds we specify a normalized residual $e$ with $\E e^2=1$ and $\E Xe=0$. Set $Y=e/M$ for a common $M\ge\max(1,\sup|e|)$ within each comparison. Thus $L=M^{-2}$, $\beta_*=0$ and $|Y|\le1$. Both marginals and the supplied moments are identical across the alternatives. A gap larger than $2\ee$ in the target implies that a successful estimator distinguishes the alternatives with transcript total variation at least $1/3$. We include the two baseline arguments from~\cite{labels}.

\smallhead{The diagonal cost $D$.}
Put $u=(8\ee)^\tau$, $w=h/(4k)$. If $u>w$ then $D$ is bounded by a constant depending only on $q$. Otherwise place input mass $w$ uniformly on $h$ coordinate unit vectors and the rest at zero. Use a fair sign times magnitude $b=u^{-1/q}$ with total probability $u$, and otherwise magnitude $a$ with $a^2=(1-u^{1/\tau})/(1-u)\le1$. The high magnitude occurs only at zero under the first law, and only at the nonzero inputs with common conditional probability $u/w$ under the second. The normalized second moment is one and the $q$th moment is at most two. The mean is zero at each input. A nonzero row has leverage at least $3/4$ in expectation since the probability of another identical row is at most $(k-1)/(4k)$. Hence the target gap is at least $3u(b^2-a^2)/4>2\ee$ for small $\ee$. Conditional response laws have total variation at most $u/w$ at each input. Coupling the answers until the first disagreement shows that $n$ adaptive queries have distance at most $nu/w$. This gives $\Omega_q(D)$.

\smallhead{A useful design on $m$ axes.}
Let $1\le m\le h$. Choose a uniform coordinate $i\in[m]$ and a fair orientation $\eta$. Independently let
\begin{equation}\label{e:anchors}
 (A,\xi)=
 \begin{cases}
 (\beta/(1-\beta),1),&\text{with probability }1-\beta,\\
 (1,-1),&\text{with probability }\beta,
 \end{cases}\qquad \beta=1/(100k).
\end{equation}
Take $X=\eta A e_i$ with $e_i$ the coordinate vector, and residual $e=\eta\xi V_i$ for a fresh scalar $V_i$ independent of the orientation and scale. Since $\E A\xi=0$, the normal equations hold for arbitrary means $u_i=\E V_i$. For fixed conditional second moments,
\begin{equation}\label{e:axes}
 1-R_k=\text{constant}+\gamma\|u\|^2/m,\qquad \gamma\ge1/8 .
\end{equation}
Indeed distinct axes do not interact. For two rows on one axis, conditional on that axis, the coefficient inside the expected off-position projector is
$\xi_1\xi_2 A_1 A_2/(A_1^2+A_2^2+S)$, with $S$ the background energy on the axis. With probability at least $.99$ all scales are small. The ratio then equals $1/(2+N)$ for $N\sim\mathrm{Bin}(k-2,1/m)$. A negative term requires a large scale in one of the first two positions and is bounded in magnitude by $1/2$. Jensen's inequality gives expectation at least $.99/(2+k/m)-\beta\ge m/(4k)$. Multiply by $(k-1)/m$ for \eqref{e:axes}.

\smallhead{The universal cost $\ee^{-2}$.}
Take $m=1$ and use sign-valued $V_1$ with means $1/4$ and $1/4+64\ee$. Their gap in \eqref{e:axes} is at least $4\ee$. For small $\ee$ the relative entropy per label is $O(\ee^2)$ at every input. The chain rule and Pinsker's inequality give the lower bound, including on the sign subclass.

\smallhead{A location hidden until a large label appears.}
Take
\[
 m=\min\{h,\lfloor c_q\ee^{-\tau}\rfloor\},\qquad
 r=(32\ee m^{1/\tau})^\lambda,\qquad p=r/m .
\]
Take $c_q$ small enough that $r\le1/2$. Draw a hidden index $I$ uniformly once. Only at $I$, with probability $r$ per label, use magnitude $b=p^{-1/q}$. All other labels have magnitude $a$ with $a^2=(1-p^{1/\tau})/(1-p)$. Signs of $V_i$ at magnitude $a$ are fair. At magnitude $b$ they are fair under the null and always positive under the alternative. Orientation keeps the observed marginal unchanged. As above the moment restrictions hold. Conditional second moments are identical between the two cases for each $I$, and the constant in \eqref{e:axes} is independent of $I$ by axis symmetry. The gap is at least
\[
 \frac{r^2 b^2}{8m}=\tfrac18 m^{-1/\tau}r^{1/\lambda}=4\ee.
\]
Couple both experiments to a reference path on which the larger magnitude is never seen. The reference choices are independent of $I$. The probability of ever leaving that path is at most $nr/m$ by a union bound over the reference queries. Thus the necessary cost is
\[
 \Omega(m/r)=\Omega_q\big(\min\{\ee^{-\tau},(h/\ee)^\lambda\}\big).
\]
The factor $r^2$ in the gap arises because two independent conditional means enter the gain, whereas the cost of finding the location depends on $r$ itself.

\section{Two orthonormal bases inside a random refit}\label{s:walsh}

We now build a design that poses a different difficulty. The interaction among its responses is exactly a known dense orthogonal pairing. A rare second scale keeps the population cross moment fixed while preserving this interaction in a typical batch.

Let $m\ge2$ be a power of two, and let $W$ be the normalized Walsh matrix on the binary group of size $m$, so $W_{ij}=(-1)^{i\cdot j}/\sqrt m$. Use $B$ orthogonal blocks of dimension $m$ each, with $mB\le d$. Draw a block uniformly. In it take a uniformly selected unit vector $z$ from the list
\[
 e_1,\ldots,e_m,\quad W e_1,\ldots,W e_m .
\]
Take $X=\eta A z$, with independent fair $\eta$ and scales as in \eqref{e:anchors}. Again use $e=\eta\xi V$, where the law of $V$ depends only on the block and the list index. Thus $\E Xe=0$. An input specifies its block, basis, index, sign and scale unambiguously. Let $f_l,g_l$ be the lists of conditional means of $V$ on the two bases in block $l$. Write $S_l$ for the sum of its $2m$ conditional variances.

\smallhead{The scale restriction matters.}
In one block the input covariance is $\beta I/[m(1-\beta)]$ since $\E A^2=\beta/(1-\beta)$. Thus the population condition number is one. The large-to-small length ratio is $100k-1$. After whitening, a coordinate attains magnitude $\sqrt{m(1-\beta)/\beta}$ with probability at least $\beta/(2m)$. This rules out a uniform sub-Gaussian bound after whitening. Bounded raw norms alone allow this behavior. The construction gives no converse for a class with a fixed whitened sub-Gaussian constant.

\begin{lemma}[Exact pairing]\label{lem:walsh}
When $k\ge256mB$, there are design constants $a_0,a_1,c,\Delta$ with $\Delta\ge1/4$ such that the expected gain of the normalized fit is
\begin{equation}\label{e:bilin}
 1-R_k=\frac1B\sum_{l=1}^B
 \left(cS_l+
 a_0\frac{\|f_l\|^2}{m}+a_1\frac{\|g_l\|^2}{m}
 +\Delta\frac{f_l^\T W g_l}{m}\right).
\end{equation}
The representation also holds without the sample-size condition, with no positive lower bound asserted then. For $B=1$ it suffices that $k\ge64m$.
\end{lemma}
\begin{proof}
Fix the number $N\ge1$ of samples in a single block, and consider its gain divided by $N$. Different blocks have orthogonal design columns supported on disjoint rows. Row orientations can be removed by simultaneously multiplying designs and responses by the corresponding signs. Conditional response noise adds the sum of its variances weighted by the expected leverages divided by $N$. By symmetry all $2m$ weights agree. Indeed the binary translations permute the first basis transitively and preserve the second up to signs. The Walsh transform interchanges the two bases. Row signs leave diagonal leverages unchanged.

For the mean part, the expected gain is a quadratic form in $f,g$. Under a signed permutation of the physical vectors taking the two lists into themselves up to signs, the same reindexing and signs act on the means. This follows by a change of coordinates on the design and a simultaneous sign change on the corresponding rows and responses. More explicitly, let $P_a$ be binary translation and $D_a$ the diagonal multiplication by $(-1)^{a\cdot i}$. Since $P_a W=W D_a$ and $D_a W=W P_a$, the form is invariant under $(P_a f,D_a g)$ and $(D_a f,P_a g)$. Each diagonal block commutes with all translations and sign matrices, and hence is scalar. The signs force all off-diagonal entries to zero and translations equalize the diagonal. If $T$ is the cross matrix, $TW^\T$ commutes with both families as well. Hence $T$ is a scalar multiple of $W$. Denote the cross coefficient in the normalization of \eqref{e:bilin} by $\Delta_N$.

To bound it, test the mean quadratic form on $f$ with independent fair signs and $g=\pm W^\T f$. These are auxiliary vectors for evaluating a quadratic form, with no moment restriction required. Averaging over $f$ gives gains whose difference is $2\Delta_N$. For every realized design, either expected gain lies in $[0,1]$ by the projector inequality and the unit second moments of all coordinates. In particular $|\Delta_N|\le1/2$.

First suppose $N\ge64m$. With probability at least $.99$ there are no large scales since $N\le k$. On that event the common scale can be removed. Let $D$ have rows $z_i^\T$ and let $D_-$ result from negating just the rows from the second basis. The two response vectors are $Df$ and $D_- f$. The first has expected gain one. The second has expected gain
\[
 \frac1N\E\tr(H D_- D_-^\T),\qquad H=\operatorname{proj}_{\mathrm{col}(D)} .
\]
Set $P=(m/N)DD^\T$. Each row has second moment matrix $I/m$, and its signed outer product with the corresponding row of $D_-$ has mean zero. Hence
\[
 \E\|D^\T D_-\|_F^2=N,\qquad
 \E\|D_-D_-^\T\|_F^2=\E\|DD^\T\|_F^2=N+N(N-1)/m .
\]
The first identity follows by summing the independent mean-zero matrices, each of squared Frobenius norm one. For the second, each distinct ordered pair has mean squared inner product $1/m$. Since $HP=P$, $\tr P=m$ and $\rank H\le m$,
\[
 \E\|H-P\|_F^2\le m(m-1)/N .
\]
Replacing $H$ by $P$ in the second gain gives $m/N$. The remaining term is bounded by Cauchy--Schwarz, giving total at most
\[
 m/N+\sqrt{m/N+(m/N)^2}<.15.
\]
Allowing the exceptional scales, $2\Delta_N\ge .99(1-.15)-.01>.8$.

Finally the gain of a block contributes with weight $N/k$. Under this weighting the common distribution of its size is $1+\mathrm{Bin}(k-1,1/B)$ after normalization. When $k\ge256mB$, its mean is at least $256m$ and its variance at most its mean, so the probability of $N<64m$ is less than $.02$ by Chebyshev. Averaging $\Delta_N$ using the lower bound $-1/2$ on exceptional sizes proves $\Delta\ge1/4$. For $B=1$ the size is exactly $k$.
\end{proof}

\subsection{The cost of a fixed list with one large direction}

We show the minimum in \eqref{e:fixed} is necessary. Take $B=1$ and $m$ a power of two comparable, up to constants depending only on $q$, to
$\min(h,\ee^{-2\tau})$. Take the constant small enough that $k\ge64m$ and
$t=16\ee m^{1/(2\tau)}\le1/2$. When this would give $m<2$, the required bound is covered by the universal $\ee^{-2}$ cost. Choose a hidden column $j$. At that coordinate of the second basis the magnitude of $V$ is $b=m^{1/q}$. At the other $2m-1$ coordinates it is
\[
 a=\sqrt{(2m-b^2)/(2m-1)}\in[1/\sqrt2,1].
\]
The second moment is one and the $q$th moment is at most $3/2$. On the first basis use the deterministic list $f=a\sqrt m\,W e_j$. On the second basis all signs are fair except at $j$, where their mean is $+t$ or $-t$, so $g=\pm bt e_j$. Orientation makes the full marginal of the observed label independent of the column and hypothesis. By \eqref{e:bilin}, the two targets, independent of $j$ within each hypothesis, differ by
\[
 2\Delta a b t/\sqrt m>2\ee .
\]
For fixed $j$ the two conditional label laws differ only at the corresponding second-basis index, with relative entropy $O(t^2)$ there. For a randomized list fixed before seeing labels, average over a common uniform $j$ and also reveal $j$ to the decoder after sampling. The expected number of hits is at most $n/m$. The relative entropy of these enlarged observations is $O(nt^2/m)$. Pinsker's inequality forces
\[
 n\gtrsim m/t^2\asymp_q \min(h^{2/q}\ee^{-2},\ee^{-2\tau}).
\]
The labels on the first basis can identify the column. This argument makes essential use of the fixed list.

\section{What can be learned from a dense pairing?}\label{s:gauss}

For the remaining terms we need quantitative control at tolerances tending to zero. We give the Gaussian comparison of Amidi~\cite{amidi}, followed by the conversion used here. Repeated probes in the Gaussian comparison read a fixed table. In the regression application this table will specify part of a law, and repeated conditional responses will be independent under that law.

\begin{lemma}[Gaussian transcript bound, Amidi~{\cite[Lemma B.3]{amidi}}]\label{lem:amidi}
A table of $M$ real entries consists of centered jointly Gaussian variables of variance one and absolute pairwise correlations at most $\mu$. Compare it with independent standard normals. For $1\le n\le M$ probes the transcript laws have distance
\[
 \TV\ \le C n\mu\sqrt{1+\log(M/n)} .
\]
For simultaneous probes the bound is $C n\mu$. Randomization is allowed.
\end{lemma}
\begin{proof}
Include the coins and fix them. Repeated reads can be supplied from memory, padding the observed list to $n$ distinct reads. The assertion is immediate for $n\mu>1/2$ or $\mu=0$. Otherwise write $G=I+H$ for the covariance submatrix on the chosen list. It satisfies $\|H\|_{\op}\le n\mu\le1/2$ and $\det G\le1$. Under the independent law $P$, the answers $a_1,\ldots,a_n$ are iid standard normals. Under the correlated law $P'$ the joint density on the set of answers producing any particular list is the ordinary density with covariance $G$ restricted to that set. These sets partition the answer space. This calculation does not condition on the event of choosing the list.

Using $G^{-1}-I=-H+HG^{-1}H$, the log density ratio gives
\[
 2\kl(P\Vert P')=\E_P[\log\det G-a^\T H a+a^\T HG^{-1}Ha]
 \le 2\E_P\|Ha\|^2.
\]
Indeed each summand $H_{ij}a_i a_j$ for $i<j$ has mean zero because the index of the $j$th read is chosen before $a_j$. For a fixed list the right side is at most $2n^2\mu^2$.

For adaptive selection, let $C$ denote the full covariance with the identity subtracted, and $i_j$ the index at step $j$. For each fixed possible index $i$ the variable $Z_i=\sum_j C_{i,i_j}a_j$ has moment generating function bounded by $\exp(\lambda^2 n\mu^2/2)$ at real $\lambda$, by successive conditioning. Thus $\E_P\exp(Z_i^2/(4n\mu^2))\le\sqrt2$ by integrating the generating function at an independent centered Gaussian argument of variance $1/(2n\mu^2)$. Since $\|Ha\|^2=\sum_{j=1}^n Z_{i_j}^2$ and the indices are distinct, Jensen gives
\[
 \exp\left(\frac{\E_P\|Ha\|^2}{4n^2\mu^2}\right)
 \le\frac1n\E_P\sum_{i=1}^M\exp\left(\frac{Z_i^2}{4n\mu^2}\right)
 \le\sqrt2 M/n .
\]
Pinsker's inequality proves the claim.
\end{proof}

\begin{lemma}[Pairing at adjustable signal]\label{lem:sine}
For $0<\rho\le1/2$, there are two distributions on pairs of sign lists $f,g\in\{-1,1\}^m$ under which
\[
 T=f^\T Wg/m,\qquad
 \E_\pm T=\pm \exp(-1)\sqrt m\sinh(\rho/\sqrt m),\qquad
 \Va_\pm(T)\le C/m.
\]
The two transcript laws of $n\le 2m$ adaptive probes of the signs have distance at most
\[
 C n\rho\sqrt{1+\log(2m/n)}/\sqrt m,
\]
or $C n\rho/\sqrt m$ for fixed lists.
\end{lemma}
\begin{proof}
Take two standard Gaussian vectors $A,B$ with cross covariance $\pm\rho W$, equivalently $B=\pm\rho W^\T A+\sqrt{1-\rho^2}\,G$ for independent standard Gaussian $G$. Given these vectors generate all signs independently once, with means $\sin A_i$ and $\sin B_j$. For standard normal variables with correlation $c$ the expected product of their sines is $\exp(-1)\sinh c$ by the cosine difference formula. This gives the stated mean since $|W_{ij}|=1/\sqrt m$.

Conditional on $A,B$, center each sign list by its mean. Expansion gives two linear parts and one bilinear part in the centered lists. Their covariances vanish, and their conditional variances are each at most $1/m$ by orthogonality of $W$, the coordinate variance bound one and $\|W\|_F^2=m$. The remaining conditional mean is
\[
 F(A,B)=m^{-1}\sin(A)^\T W\sin(B).
\]
The squared gradient is at most $2/m$ since the cosine factors are bounded by one. The full covariance has operator norm $1+\rho\le 3/2$. Thus $\Va(F)\lesssim1/m$ by the Gaussian Poincar\'e bound. To see the bound up to constants, write $(A,B)=LZ$ for standard normal $Z$, take an independent copy $Z'$, and integrate the derivative of $F(L(Z\cos t+Z'\sin t))$ over $0\le t\le\pi/2$. At each time the velocity before applying $L$ is standard normal independent of the position. Cauchy--Schwarz gives $2\Va(F)\le(\pi/2)^2\|L\|_{\op}^2\sup\|\nabla F\|^2$.

The sign observations can be simulated from the corresponding Gaussian coordinates and independent uniforms, caching each sign. For a simultaneous sign list the Gaussian list is also simultaneous. Apply Lemma~\ref{lem:amidi} with $M=2m$, $\mu=\rho/\sqrt m$ to both alternatives and use the triangle inequality through the independent Gaussian law.
\end{proof}

\subsection{A lower bound with or without adaptive choices}

If $k<64$, the two dimension terms below are covered by $\ee^{-2}$ since $h\le k$. Otherwise take $m$ to be the largest power of two at most $\min(d,k/64)$. Then $h/128\le m\le h$, $64m\le k$ and $m\le d$. If $m=1$ or $m\ee^2$ is bounded by a sufficiently large constant, the claims again follow from the $\ee^{-2}$ lower bound. In the remaining case use Lemma~\ref{lem:walsh} with one block.

Use deterministic conditional $V$ equal to the sign at the appropriate coordinate of $f,g$ drawn from Lemma~\ref{lem:sine}. The normalized residual is always a sign. Every fixed table gives exactly the same disclosures, and by \eqref{e:bilin}
\[
 1-R_k=a_0+a_1+\Delta T .
\]
A conditional label is simulated with at most one table probe. For $\rho=64\ee$ and $\ee$ sufficiently small, the two mean gains differ from the center $a_0+a_1$ by at least $4\ee$. With probability at least $11/12$ on each side the true gain is within $\ee$ of its mean, by Lemma~\ref{lem:sine} and the assumption on $m\ee^2$. Here $|\Delta|\le1/2$ as shown in Lemma~\ref{lem:walsh}. A uniformly successful estimator gives a test with success at least $2/3-1/12$ under each mixture. Thus the transcript distance is at least $1/6$.

For a fixed list this proves $n\gtrsim\sqrt m/\ee$. For adaptive choices it proves
\[
 n\gtrsim \frac{\sqrt m}{\ee\sqrt{\log(2+\ee\sqrt m)}} .
\]
For clarity, set $x=\ee\sqrt m$ and $L_x=\log(2+x)$. At $n=c\sqrt m/(\ee\sqrt{L_x})$ the distance bound is at most a constant times
$c\sqrt{(1+\log(2x\sqrt{L_x}/c))/L_x}$, below $1/6$ for small fixed $c$ uniformly for $x$ bounded away from zero. The bound is increasing in $n\le2m$ and larger budgets already satisfy the claim. This finishes the adaptive lower bound in Theorem~\ref{th:main} and the lower bounds of Corollary~\ref{co:sign}.

\subsection{A hidden block for simultaneous queries below the fourth moment}

For $q\ge4$ the last minimum in \eqref{e:fixed} equals $\sqrt h/\ee$, already proved necessary. For $2<q<4$ put $B=\lfloor(1/(128\ee))^\tau\rfloor$, taking $\ee$ small so that $B\ge2$. Fix a sufficiently large constant $C_q$ for the construction below.

If $h\le C_q B$, the last minimum is at most $h/\ee$. In this range
\[
 \frac{h/\ee}{h^{2/q}\ee^{-2}}=\ee h^{1/\tau}\lesssim_q 1,\qquad
 h^{2/q}\ee^{-2}\lesssim_q\ee^{-(\tau+1)}\le\ee^{-2\tau}.
\]
Thus the large-direction lower bound from Section~\ref{s:walsh} already covers the last minimum. This comparison uses the fixed-list lower bound, since finding a hidden location alone need not be sufficiently costly.

For $h>C_q B$ choose $m$ a power of two comparable to $h/B$, with $256mB\le k$ and $mB\le d$, large enough for the fixed-signal concentration below. We prove a lower bound of order $\sqrt h\,\ee^{-\tau/2}$ in this regime.

Select a uniform hidden block. On this block take $V$ equal to $B^{1/q}$ times the sign list of Lemma~\ref{lem:sine}, now with $\rho=1/2$. On every other block $V$ is a fresh fair sign times $a$, where
\[
 a^2=\frac{1-B^{-1/\tau}}{1-1/B}\le1 .
\]
The second moment is one and the $q$th absolute moment at most two. The marginal is independent of the hidden block and signs. Formula \eqref{e:bilin} gives the gain as a common constant plus $\Delta B^{-1/\tau} T$. Indeed active conditional variances vanish, inactive conditional means vanish and all squared means and variances have fixed block sums. The mean shifts are each at least $B^{-1/\tau}/(8\exp(1))>4\ee$. Since $B^{-1/\tau}\asymp_q\ee$ and $m$ can be assumed sufficiently large, the probability of deviation by more than $\ee$ is at most $1/12$ on each side.

Given the common hidden location and a fixed input list, only probes in that block require the table. Labels elsewhere can be simulated with identical independent randomness. For $b$ listed inputs there, the distance is at most $C b/\sqrt m$ by Lemma~\ref{lem:sine}, using the trivial bound one if $b>2m$. Average over the location and the algorithm's coins. The expected number of probes in that block is $n/B$. The distance required for testing implies
\[
 n\gtrsim B\sqrt m\asymp_q \sqrt h\,\ee^{-\tau/2}.
\]
This argument allows every joint distribution on simultaneous input lists. Combining the separate lower bounds by taking a maximum, equivalent to their sum up to constants, completes Theorem~\ref{th:main}.

\section{An unlabeled pool with one label per row}\label{s:pool}

The constructions above have a finite-pool implementation. Here the public information changes. Supply the population predictor $\beta_*$ and residual scale $\sqrt L$ directly. The input law can be unknown. These two quantities cannot simply be computed from $\E XY,\E Y^2$ without the input second moment. Draw $M$ iid inputs. Each pool \emph{index} can reveal its associated response once, even when some input values coincide. Conditional on the pool the responses are independent. No other inputs need to be queried.

\begin{proposition}[A sufficient pool size]\label{p:pool}
Fix $q>2$, $k\ge2$ and sufficiently small $\ee$. Let $n$ be a sufficiently large constant multiple, depending on $q$, of the fixed or adaptive label upper bound in \eqref{e:fixed} or \eqref{e:adapt}. Set $s=\min(2,q/2)$ and $\nu=s/(s-1)$. The corresponding accuracy, success probability and round bound hold with at most $n$ paid labels if
\[
 M\ \ge\ C_q\left\{k^2/\ee+k\ee^{-\nu}
       + n^2\left(\ee^{-\nu}+kh^2/\ee\right)\right\}.
\]
The procedure uses polynomially many real arithmetic operations, draws and evaluations of fixed powers in $M,k,d,1/\ee$ at fixed $q$. The constants do not depend on the support size or its smallest mass.
\end{proposition}

\begin{proof}
First give the analyst a fictitious fresh response at every repeat of a pool index. We remove this extra access in the last step.

\smallhead{The empirical target.}
For a tuple of $k$ inputs define
\[
 \gamma(x_1,\ldots,x_k)
 =\E[\mathbf e^\T H\mathbf e/k\mid x_1,\ldots,x_k],
\]
using independent responses even for repeated inputs. Its population mean is $G=1-R_k$. Its mean $G_M$ under $k$ uniform indices with replacement is the target for the empirical calculation. We do not refit the population center or change its scale. The empirical conditional $q$th moment averaged over the pool is bounded by an absolute constant except with arbitrarily small fixed probability by Markov. Consequently every upper-bound argument for the gain still applies with changed constants. Those arguments use an upper moment bound and the projection identity for the residuals, without requiring empirical normal equations or exact unit second moment.

For the empirical error, $0\le\gamma\le k^{-1}\sum_i \E[e^2\mid x_i]$. Thus $\E \gamma^s\le2$ under independent inputs. For each fixed repetition pattern the expected value is at most one, since each index has the original marginal. The contribution to $\E|G_M-G|$ from patterns with a repeated index is at most $k(k-1)/M$, including their share of $G$. For distinct indices the complete average is the conditional expectation over a random permutation of the mean on $r=\lfloor M/k\rfloor$ disjoint groups. Unconditionally those groups are independent. Truncation at $r^{1/s}$ gives expected tail loss at most $2r^{-1/\nu}$ and standard deviation of the truncated mean at most $\sqrt2 r^{-1/\nu}$. Jensen's inequality bounds the complete average by the same error order. Thus $|G_M-G|\le\ee/8$ except with arbitrarily small fixed probability for large enough $C_q$.

\smallhead{Polynomial computation of the empirical kernel.}
Use index probabilities $p_i=1/M$, treating equal inputs as separate indices. Each of $N=\lceil C_q k^2\ee^{-2}\log(2M)\rceil$ independent empirical backgrounds of length $k-2$ gives a matrix with entries $(k-1)H_{12}(x_i,x_j)/M$ on inserting the designated pair. Use the \emph{same} background for all entries of that matrix. The fixed-background positivity proof makes each draw positive semidefinite, of trace at most $k/2$. The mean $\widehat K$ of the draws therefore satisfies
\[
 \E\|\widehat K-K\|_F^2\le k^2/(4N),
 \qquad \E\tr\widehat K=\tr K\le h
\]
conditional on the pool, where $K$ now denotes the exact empirical kernel. For the diagonal use $N$ backgrounds of length $k-1$ to average the conditional leverages. A union bound and Hoeffding's inequality give maximum entry error at most $\eta=c_q\ee$ with arbitrarily high fixed probability. At the same time $\|\widehat K-K\|_{\op}\le\eta$, $\tr\widehat K\le C h$ and the average estimated leverage is at most $C h/k$, by Markov. Increase constants before taking the union bound.

Divide $\widehat K$ by $1+\eta$ to preserve contraction on this event. Its distance to $K$ is then at most $2\eta$ in operator norm. The diagonal and quadratic target changes together are bounded by $3\eta$ times the empirical residual second moment. This costs at most $\ee/8$ for small enough $c_q$. With these replacements the trace, row and moment inequalities used in both estimators change by at most constant factors. In particular no relative approximation to a tiny proposal probability is needed. All matrices are obtained by polynomially many least-squares solves on the pool. Only the operation count is asserted for potentially ill-conditioned inputs.

\smallhead{One use of each index.}
Write $a,K,t,b,Z,C$ for the resulting estimated quantities, using the notation in \eqref{e:tilt}. Ignore the quadratic term if $t<c_q\ee$, at error at most $t\|v\|^2$ by positivity. Otherwise $b_i/p_i\lesssim_q k/\ee$ since each sampled diagonal is at most $(k-1)p_i/2$. Ignore the leverage term if $Z_{\rm lev}=\sum_i p_i a_i^\nu<c_q\ee^\nu$, using H\"older's inequality to bound it by $Z_{\rm lev}^{1/\nu}(\E |e|^{2s})^{1/s}$. Otherwise its sampling density relative to $p$ is at most $C_q\ee^{-\nu}$.

In a direction update with pilot statistic $A$ and $T=\sum_i b_i A(i)^2$, replace the mixture with
\[
 w'=\left(1-\frac T{2(1+T)}\right)w+\frac{A^2}{2(1+T)} .
\]
Use $A=\widehat g$ for Lemma~\ref{lem:gradient}, or the maximum of partial sums and $w=1$ in Section~\ref{s:heavy}. This density is at least $w/2$. The second-moment arguments use $1+T$ in place of $T$, adding only $O_q(1/n)$ to the variance. For the initial proposal in Lemma~\ref{lem:location}, $\|r\|_\infty\le1+C h\,n_0^{-1}\sum |Z_a|^q$ on its $n_0$ pilot draws, using \eqref{e:row}. This is $O_q(h)$ with arbitrarily high fixed probability. In either direction update $\|A\|_\infty$ is bounded by $C h$ times the sample mean of $|Z|/w$ under $bw$. Its conditional expectation bound uses $\E_{bw}|Z|/w=\E_b|Z|=O_q(1)$. Thus with arbitrarily high fixed probability every direction update has density at most $C_q h^2$ relative to $b$. There are only constantly many such updates.

Abort before any batch violating these caps. Along the fictitious experiment each requested index now has conditional mass at most $C_q(\ee^{-\nu}+kh^2/\ee)/M$ given previous draws, including earlier choices in the same batch. A union bound over at most $n^2$ pairs controls the probability of requesting any index twice. Up to the first repeat the actual pool experiment has exactly the same law, and the algorithm may abort on that repeat. By increasing the constants, all exceptional probabilities together can be made smaller than $1/6$. The label algorithms run at a suitable constant fraction of $\ee$ and failure probability at most $1/6$. Combining the estimates proves the claim.
\end{proof}

The pool bound is sufficient. It does not establish a minimal unlabeled budget or handle errors in the supplied center and scale. The distinction matters when $L$ is small. For confidence $1-\delta$, independent repetitions on disjoint pools and a median preserve the round bound at a factor $O(\log(2/\delta))$ in both budgets.

\section{Numerical checks}\label{s:test}

The accompanying script \emph{check.py} tests several identities on small finite designs and the scaling of the sign construction. The tests are diagnostics. The proofs give the uniform rates.

\smallhead{Rate comparisons.}
Following the small-dimensional counterexample in Remark~\ref{rm:cap}, we added a check of the power laws using exact rational arithmetic. Substitute $h=\ee^{-a}$ and $k=\ee^{-b}$ for $0\le a\le b$, ignoring integer rounding and the logarithm. We tested $1,405$ triples $(q,a,b)$ at 13 moment orders ranging from $201/100$ to $100$, including $8/3$ and $4$. The exponent of \eqref{e:fixed} agreed in every case with the maximum obtained from the lower-bound constructions in their applicable regimes. The adaptive exponent was never larger than the fixed exponent, which in turn never exceeded the passive exponent of~\cite{labels}. These comparisons check the rate expressions and regime boundaries. They do not test constants or replace the proofs.

\smallhead{Two bases and two scales.}
For $m=2$, $k=3,5$, with and without \eqref{e:anchors}, and $m=4$, $k=5$ without anchors, we enumerate the multinomial input counts. Orientations can be removed exactly. For each realized design we compute the projector by pseudoinversion, accumulate the quadratic form on list means and separately evaluate the gain for the large-direction alternatives with $q=4$, $t=1/4$. The maximum absolute discrepancies were below $3\cdot10^{-16}$ for the scalar and Walsh blocks including the noise weights, and $6\cdot10^{-16}$ for the predicted gain difference. Without anchors these are checks of the regression quadratic form before imposing the normal equations. Small batches need not have a large cross coefficient. For example at $m=2$ and $k=3$, $\Delta$ with the rare scale was $.12430$.

In the lower-bound regime, for each of $(m,k)=(4,256),(16,1024)$ we drew $1,024$ independent designs with the scale law in \eqref{e:anchors}. We evaluated half the gain difference for the two tests $g=\pm W^\T f$, integrating $f$ by its second moment and solving least squares directly. Estimated coefficients were $.49115$ and $.49166$ with Monte Carlo standard errors $.00039$ and $.00013$ respectively (seed 81701).

\smallhead{Pilot laws.}
We used four rows $(1,0),(0,1),(.75,.5),(.2,.9)$ of masses $.4,.3,.2,.1$ and $k=4$. The conditional magnitudes were proportional to $.95,.8,.7,1.75$, rescaled to make $\E e^2=1$. Sign probabilities gave conditional means $-.1325,.163333\ldots,.5,-1.1$, satisfying the two normal equations. The fourth moment was $1.56559$. Exact enumeration of the input designs gave $Q=.00641903$ and $1-R_k=.49976803$, to the shown precision.

For batches of size two we enumerated all conditional pilot outcomes, using both $w=1$ in Lemma~\ref{lem:gradient} and the additional pilot of Lemma~\ref{lem:location} with $q=3$. We checked the final conditional first-projection second moments and pair variances by summing the ordered label pairs. For the ordered estimator of Section~\ref{s:heavy}, we repeated the comparison to the corresponding conditional variance at each $J=0,\ldots,5$. Maximum absolute disagreement in the moment checks was below $10^{-14}$. The raw two- and three-round estimates were unbiased up to this tolerance. The ordered estimate had signed biases $.00909,-.01413$ at $J=0,1$, and zero to numerical precision at $J\ge2$. Cancellation means the absolute bias need not decrease at each cutoff. At these tiny sample sizes the variance is substantial. The numerical checks do not compare label efficiency on trained models.

\smallhead{Weak Gaussian pairings.}
For the sign prior in Lemma~\ref{lem:sine} we used $4,096$ independent draws per cell and seed 81702. Table~\ref{tab:sine} compares the two empirical means to their predicted absolute magnitude. Over the six cells the variance multiplied by $m$ lay between $.97$ and $1.04$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$m$ & Predicted magnitude & $\rho=.15$ & $\rho=-.15$ & Larger standard error\\
\midrule
64 & .05519 & .05241 & $-.05567$ & .00197\\
256 & .05518 & .05480 & $-.05710$ & .00099\\
1,024 & .05518 & .05539 & $-.05426$ & .00050\\
\bottomrule
\end{tabular}
\caption{Pairing $f^\T Wg/m$ under randomized signs of correlated Gaussian coordinates. The last column reports the larger Monte Carlo standard error of the two empirical means, rounded.}\label{tab:sine}
\end{table}

\smallhead{Label budgets on a noisy Walsh family.}
Set $k=64m$, $q=4$, $B=1$ block and a uniform hidden column $j$ in Lemma~\ref{lem:walsh}. Use magnitude $b=m^{1/4}$ at column $j$ of the second basis and $a=\sqrt{(2m-b^2)/(2m-1)}$ elsewhere. The two mean vectors are
\[
 f=a\xi\sqrt m\,We_j,\qquad g=b t e_j,\qquad
 \xi=.8,\qquad t=\pm .6m^{-1/4}.
\]
The sign of $t$ is fair per replicate. This variant includes noise on both bases, retaining the moment bound and the centered normal equations of the large-direction construction. Both procedures use $n/2$ uniform first-basis queries. Decode the column maximizing the empirical sign correlation with a Walsh column. The fixed list spends the remaining labels equally across all second-basis columns. The adaptive list spends them at the decoded column. Only results from that column enter the second estimate. Unused fixed labels are still charged.

Estimate $\xi$ by the selected correlation, $t$ by the selected second-basis average sign, and use $(r\bar s^2-1)/(r-1)$ for each square from $r$ signs. Substitute into \eqref{e:bilin}, including the conditional variance term. Selection can bias this estimate. We use common design coefficients for estimation and scoring, calibrated by 192 independent multinomial batches per size. Symmetry gives $a_0=a_1$ and we use $c=1/(2k)$ for full rank. All calibration batches had full rank. The unconditioned discrepancy in this last coefficient is at most $m e^{-32}/(2k)$ by missing a coordinate on the first basis. Thus the reported errors concern the calibrated functional. They exclude uncertainty from the common design calibration.

Figure~\ref{fig:curves} uses $m=16,32,64,128,256$, $n/m=4,8,16,32,64,128$ and seed 737125. At $m=256,n=4096$ the fixed and adaptive mean squared errors were $.001134$ and $.0000315$. Over the five sizes the fitted slopes of $\log$ average $n\,\mathrm{MSE}$ against $\log m$ were $.502$ and $-.096$. For comparison, scaling as $\sqrt m/n$ and $1/n$ would give label costs $\ee^{-3}$ and $\ee^{-2}$ at $m\asymp\ee^{-2}$ and target mean squared error $\ee^2$. These finite curves test specified procedures on a structured subfamily. The theorem concerns worst-case probability of error.

\begin{figure}[!ht]\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\footnotesize]
\node[navy] at (120.000,156.000) {\textbf{MSE}};
\node[navy] at (337.500,156.000) {\textbf{$n\,\mathrm{MSE}$}};
\draw[graytext!20] (0.000,22.176)--(240.000,22.176);
\node[graytext,anchor=east] at (-1.000,22.176) {$10^{-5}$};
\draw[graytext!20] (0.000,56.294)--(240.000,56.294);
\node[graytext,anchor=east] at (-1.000,56.294) {$10^{-4}$};
\draw[graytext!20] (0.000,90.412)--(240.000,90.412);
\node[graytext,anchor=east] at (-1.000,90.412) {$10^{-3}$};
\draw[graytext!20] (0.000,124.529)--(240.000,124.529);
\node[graytext,anchor=east] at (-1.000,124.529) {$10^{-2}$};
\draw[graytext!20] (290.000,24.167)--(385.000,24.167);
\node[graytext,anchor=east] at (289.000,24.167) {$2^{-2}$};
\draw[graytext!20] (290.000,72.500)--(385.000,72.500);
\node[graytext,anchor=east] at (289.000,72.500) {$2^{0}$};
\draw[graytext!20] (290.000,120.833)--(385.000,120.833);
\node[graytext,anchor=east] at (289.000,120.833) {$2^{2}$};
\node[graytext] at (0.000,-8.000) {$2^{6}$};
\node[graytext] at (53.333,-8.000) {$2^{8}$};
\node[graytext] at (106.667,-8.000) {$2^{10}$};
\node[graytext] at (160.000,-8.000) {$2^{12}$};
\node[graytext] at (213.333,-8.000) {$2^{14}$};
\node[graytext] at (240.000,-8.000) {$2^{15}$};
\node[graytext] at (290.000,-8.000) {$16$};
\node[graytext] at (337.500,-8.000) {$64$};
\node[graytext] at (385.000,-8.000) {$256$};
\node[graytext] at (120.000,-23.000) {Labels $n$};
\node[graytext] at (338.000,-23.000) {Basis size $m$};
\node[text=navy] at (18.000,176.000) {$m=16$};
\node[text=clay] at (80.000,176.000) {$m=64$};
\node[text=pine] at (142.000,176.000) {$m=256$};
\draw[navy,solid] (204.000,176.000)--(222.000,176.000);
\node[navy,anchor=west] at (225.000,176.000) {Fixed};
\draw[navy,line width=.85pt,solid] (0.000,135.822)--(26.667,123.674)--(53.333,112.383)--(80.000,102.365)--(106.667,92.206)--(133.333,82.453);
\draw[navy,fill=navy] (0.000,135.822) circle[radius=1.7pt];
\draw[navy,fill=navy] (26.667,123.674) circle[radius=1.7pt];
\draw[navy,fill=navy] (53.333,112.383) circle[radius=1.7pt];
\draw[navy,fill=navy] (80.000,102.365) circle[radius=1.7pt];
\draw[navy,fill=navy] (106.667,92.206) circle[radius=1.7pt];
\draw[navy,fill=navy] (133.333,82.453) circle[radius=1.7pt];
\draw[clay,line width=.85pt,solid] (53.333,124.784)--(80.000,113.752)--(106.667,103.089)--(133.333,92.244)--(160.000,82.775)--(186.667,71.627);
\draw[clay,fill=clay] (53.333,124.784) circle[radius=1.7pt];
\draw[clay,fill=clay] (80.000,113.752) circle[radius=1.7pt];
\draw[clay,fill=clay] (106.667,103.089) circle[radius=1.7pt];
\draw[clay,fill=clay] (133.333,92.244) circle[radius=1.7pt];
\draw[clay,fill=clay] (160.000,82.775) circle[radius=1.7pt];
\draw[clay,fill=clay] (186.667,71.627) circle[radius=1.7pt];
\draw[pine,line width=.85pt,solid] (106.667,113.930)--(133.333,103.424)--(160.000,92.273)--(186.667,82.040)--(213.333,72.358)--(240.000,62.235);
\draw[pine,fill=pine] (106.667,113.930) circle[radius=1.7pt];
\draw[pine,fill=pine] (133.333,103.424) circle[radius=1.7pt];
\draw[pine,fill=pine] (160.000,92.273) circle[radius=1.7pt];
\draw[pine,fill=pine] (186.667,82.040) circle[radius=1.7pt];
\draw[pine,fill=pine] (213.333,72.358) circle[radius=1.7pt];
\draw[pine,fill=pine] (240.000,62.235) circle[radius=1.7pt];
\draw[navy,line width=.85pt,solid] (290.000,78.892)--(313.750,91.227)--(337.500,103.402)--(361.250,115.425)--(385.000,127.400);
\draw[navy,fill=navy] (290.000,78.892) circle[radius=1.7pt];
\draw[navy,fill=navy] (313.750,91.227) circle[radius=1.7pt];
\draw[navy,fill=navy] (337.500,103.402) circle[radius=1.7pt];
\draw[navy,fill=navy] (361.250,115.425) circle[radius=1.7pt];
\draw[navy,fill=navy] (385.000,127.400) circle[radius=1.7pt];
\draw[navy,densely dashed] (299.000,176.000)--(317.000,176.000);
\node[navy,anchor=west] at (320.000,176.000) {Adaptive};
\draw[navy,line width=.85pt,densely dashed] (0.000,103.811)--(26.667,95.013)--(53.333,82.655)--(80.000,74.413)--(106.667,62.630)--(133.333,52.584);
\draw[navy,fill=white] (0.000,103.811) circle[radius=1.7pt];
\draw[navy,fill=white] (26.667,95.013) circle[radius=1.7pt];
\draw[navy,fill=white] (53.333,82.655) circle[radius=1.7pt];
\draw[navy,fill=white] (80.000,74.413) circle[radius=1.7pt];
\draw[navy,fill=white] (106.667,62.630) circle[radius=1.7pt];
\draw[navy,fill=white] (133.333,52.584) circle[radius=1.7pt];
\draw[clay,line width=.85pt,densely dashed] (53.333,79.687)--(80.000,70.349)--(106.667,59.963)--(133.333,49.571)--(160.000,40.361)--(186.667,29.183);
\draw[clay,fill=white] (53.333,79.687) circle[radius=1.7pt];
\draw[clay,fill=white] (80.000,70.349) circle[radius=1.7pt];
\draw[clay,fill=white] (106.667,59.963) circle[radius=1.7pt];
\draw[clay,fill=white] (133.333,49.571) circle[radius=1.7pt];
\draw[clay,fill=white] (160.000,40.361) circle[radius=1.7pt];
\draw[clay,fill=white] (186.667,29.183) circle[radius=1.7pt];
\draw[pine,line width=.85pt,densely dashed] (106.667,58.322)--(133.333,48.722)--(160.000,39.185)--(186.667,29.232)--(213.333,18.297)--(240.000,7.664);
\draw[pine,fill=white] (106.667,58.322) circle[radius=1.7pt];
\draw[pine,fill=white] (133.333,48.722) circle[radius=1.7pt];
\draw[pine,fill=white] (160.000,39.185) circle[radius=1.7pt];
\draw[pine,fill=white] (186.667,29.232) circle[radius=1.7pt];
\draw[pine,fill=white] (213.333,18.297) circle[radius=1.7pt];
\draw[pine,fill=white] (240.000,7.664) circle[radius=1.7pt];
\draw[navy,line width=.85pt,densely dashed] (290.000,9.139)--(313.750,5.394)--(337.500,1.759)--(361.250,0.325)--(385.000,0.018);
\draw[navy,fill=white] (290.000,9.139) circle[radius=1.7pt];
\draw[navy,fill=white] (313.750,5.394) circle[radius=1.7pt];
\draw[navy,fill=white] (337.500,1.759) circle[radius=1.7pt];
\draw[navy,fill=white] (361.250,0.325) circle[radius=1.7pt];
\draw[navy,fill=white] (385.000,0.018) circle[radius=1.7pt];
\end{tikzpicture}
\caption{Squared error for the noisy Walsh family. Both axes in each panel are logarithmic. Left, mean squared error at six budgets for three basis sizes. Right, the average of $n$ times mean squared error over the same budgets at five sizes. Each cell uses 1,024 paired replicates. Monte Carlo standard errors are in the data table.}\label{fig:curves}
\end{figure}

\section{What is still open?}

The logarithmic gap between the bounds in \eqref{e:adapt} matters when the dense pairing dominates. At constant accuracy the corresponding factor is real for the sign pairing itself~\cite{amidi}. Our upper bounds hold for arbitrary finite supports, unrestricted conditional noise subject to the stated moment restriction and any accuracy in the theorem. A subsequent manuscript~\cite{adapt} reports the matching adaptive rate for $q\ge4$ and $\ee\sqrt h\ge\ee^{-(2\tau+\delta)}$ at any fixed $\delta>0$. For $q=4$ this requires $h\ge\ee^{-10-2\delta}$. The question of uniform savings across the entire accuracy and moment range remains open. It is also open whether the preliminary design for $2<q<4$ can always be absorbed into one of the next two rounds at the same cost.

Section~\ref{s:pool} removes exact marginal access for the label upper bounds if the predictor and residual scale are supplied. It gives a sufficient polynomial budget, leaving the minimal pool size and robustness to inaccurate population quantities unresolved. A conditionally linear mean removes the cross term entirely. Complexity under further restrictions on the whitened inputs is a separate question.

\end{document}